\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\documentclass[11pt,oneside]{article}
\usepackage[letterpaper,textwidth=6.15in,textheight=9.03in,headheight=14pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{fancyhdr}
\usepackage[bookmarksnumbered,hidelinks,pdfauthor={Mark Gladden - Astra 6.3},
pdftitle={Sharp variance bounds, statistical recovery and independent normalization for stationary arrays}]{hyperref}
\ifdefined\pdfglyphtounicode
  \newcommand{\mapdelimiters}[1]{%
    \pdfglyphtounicode{parenleft#1}{0028}\pdfglyphtounicode{parenright#1}{0029}%
    \pdfglyphtounicode{bracketleft#1}{005B}\pdfglyphtounicode{bracketright#1}{005D}%
    \pdfglyphtounicode{braceleft#1}{007B}\pdfglyphtounicode{braceright#1}{007D}}
  \mapdelimiters{big}\mapdelimiters{Big}\mapdelimiters{bigg}\mapdelimiters{Bigg}
  \pdfglyphtounicode{vextendsingle}{007C}\pdfglyphtounicode{vextenddouble}{2016}
\fi
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cK}{\mathcal K}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\ratio}[1]{\mathrel{\simeq_{#1}}}
\newcommand{\shift}{\mathsf T}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\bis}{\mathcal D}
\newcommand{\target}{\mathcal X}
\title{\vspace{-2em}\LARGE\bfseries Sharp variance bounds, statistical recovery and independent normalization for stationary arrays}
\author{Mark Gladden - Astra 6.3\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study stationary rows under two-sided likelihood ratio bounds across whole windows. For a prescribed finite-variance marginal and decreasing envelope, we determine the largest variance change of either sign up to constants. We quantify what an exact window law leaves unknown about long-run variance at a hard cutoff and a power-law boundary, including sharp orders for arbitrarily rare bits. For one binary sample and an envelope tending to zero, we determine the minimax root mean squared error for normalized long-run variance, with or without a risk constraint at independence. Given the envelope cap, one estimator adapts to the unknown mean and envelope up to an additive tolerance. For infinitesimal real rows, two-sided adjacent comparison and macroscopic mixing turn endpoint convergence into a L\'evy path criterion. Given convergence of independent sums, a test using two independent draws from each marginal characterizes agreement for every admissible row. Under uniform forward mixing we remove Samur's short-sum condition and classify the envelopes permitting omission of his jump-intensity condition. For fixed stationary real special linear products with two-sided adjacent comparison, strongly irreducible support and infinite second moment of the one-letter log norm, we prove two-way partial attraction at every diverging scale after a deterministic correction.
\end{abstract}
\tableofcontents
\newpage

\section{Which information determines a variance or a limit?}
A fair bit has variance $1/4$. Suppose every string of $b$ consecutive bits has the independent law. If independence across windows starts at separation $b+1$, just one lag can still affect the long-run variance. With log likelihood ratios bounded by $a$ across every cut, the largest possible change has order $a/\sqrt b$. It can have either sign. Allowing another $w-1$ lags increases this order to $a\sqrt{w/b}$ for $1\le w\le b$. If the independence threshold moves one step earlier, to $b$, the entire $b$-law determines the variance rate for \emph{every} observed law. Yet from a single string of length $b\ge4$, even with known fair marginal, the worst root error in that last problem is of order $a$ for $0<a\le1$.

We develop the distinction behind this example. First we hold the one-site distribution fixed. The relevant quantity for a range of $r$ lags is the squared first absolute moment of a centered independent $r$-sum, divided by $r$. Theorem~\ref{t:extreme} adds these quantities over levels of a likelihood bound. Attaining the sum requires controlling the law across an entire cut while using many distances at once. Second, we hold an observed local distribution fixed. Theorems~\ref{t:oracle}--\ref{t:sparseedge} bound what can still vary. At a hard cutoff the independent window is as difficult as the worst observed law up to constants. For bits of mean $p\le1/2$ the error in independent variance units in the opening example has order $a\min(\sqrt{w/b},pw)$. Third, we change the experiment to one sample. Theorem~\ref{t:risk} quantifies sampling error even when the observed bit is almost always zero.

For changing rows there are two further questions. For a given array, how does dependence enter a limiting process? Under the assumptions of Theorem~\ref{t:triplet}, when both limits exist at the same centers only the Gaussian variance can change. Corollary~\ref{c:gaussian} bounds the change after removing the jump variance. Which marginal laws and envelopes guarantee agreement with independent rows for \emph{all} choices of joint law? Theorem~\ref{t:all} answers this from two independent draws of a single letter. Formula~\eqref{e:raw} weights each allowed lag by the probability, with linear interpolation, that the squared difference times the row length reaches that lag. Necessity even at time one requires a separate argument when a truncation misses the jumps.

The last sections pursue two independent consequences. With a forward conditional mixing bound, we consider the two omissions proposed by Samur \cite[p.~252]{Sam}. Under a two-sided bound we study errors in joining words, then deduce a converse for matrix products along any prescribed sequence of lengths and scales. We separate the matrix geometry in an appendix. The elementary variance comparison and the geometric bounds used below are background estimates. We include proofs to specify exactly which uniformities are available.

\subsection{Conventions and related work}
We work with standard Borel alphabets, specifying the topology where needed. A stationary finite row has identical laws on translated intervals of the same length wherever they fit. No extension is assumed. Windows $L,R$ are ordered intervals with $\min R-\max L=k$, leaving $k-1$ omitted sites. Our principal assumption is
\begin{equation}\label{eq:qb}
 e^{-h(k)}P_L\otimes P_R\le P_{LR}\le e^{h(k)}P_L\otimes P_R,
 \qquad H\ge h(1)\ge h(2)\ge\cdots\ge0 .
\end{equation}
Here $0<H<\infty$ is fixed and $C=e^H$ unless another adjacent factor is specified. The comparison concerns probability measures on whole words. A common adjacent comparison with factor $C$ means \eqref{eq:qb} at $k=1$ with $e^{h(1)}=C$. It implies the same comparison at all separations by projection. The inequalities pass to measurable functions on each side, to reversed words and to stationary grids with equal spacing. Finite partitions and monotone classes allow the event, measure and conditional versions to be used interchangeably. In particular, for integrable functions of the two sides,
\begin{equation}\label{e:pair}
 |\Cov(U,V)|\le(e^{h(k)}-1)\E|U|\,\E|V|.
\end{equation}
Symbols $\lesssim,\asymp$ allow constants depending only on $H$ in the uniform bounds. Extra dependencies are stated. We reserve $A\ratio c B$ for the precise inequalities $c^{-1}B\le A\le cB$. Stars denote independent copies, iid within a row.

For a single infinite stationary source, a two-sided adjacent comparison implies that one may choose an envelope decreasing to zero by Bradley \cite[Theorem 4.1(2)]{Bradley}. Indeed the lower and upper relative coefficients at one are positive and finite. A standard Borel alphabet can be coded in the reals. This implication has no common rate over changing sources. We distinguish it from two weaker types of control. With $A,B$ events of the respective windows, write
\[
 \alpha_n(k)=\sup|P(A\cap B)-P(A)P(B)|,\qquad
 \phi_n(k)=\sup_{P(A)>0}|P(B\mid A)-P(B)|.
\]
The suprema include all available cuts with separation at least $k$, with empty suprema zero. The reverse coefficient exchanges the roles of $A$ and $B$. Absolute event covariance is weaker than either uniform conditional comparison. In particular $\alpha$ here does not denote total variation.

Samur's earlier criteria \cite[Proposition 3.1 and Theorems 6.2, 6.4]{SamReport} already use individual jump intensities and variances of sums after termwise truncation, under mixing hypotheses in site distance. In particular the report's Theorem 6.4 assumes uniform $\psi$-mixing, an upper adjacent ratio bound, $\phi(1)<1$ and short-sum control for a truncation, among its hypotheses. Dedecker and Louhichi \cite[Theorem 1]{DL} treat conditional convergence via block characteristics in a square-integrable setting. Balan and Louhichi \cite[Theorem 2.6]{BaLo} give a point-process criterion for stationary rows under asymptotic dependence conditions. For stable limits see also Tyran-Kami\'nska \cite[Theorems 1.1 and 3.1]{TK}. We allow the mixing length to change with the row, extract bounded truncated activity from tight endpoints, and distinguish this from a guarantee at the independent normalization. The variance calculations use classical flat-top weights. The sampling argument uses established ideas of bandwidth comparison and constrained risk. What must be determined here is the bias for arbitrary decreases in $h$, together with alternatives satisfying all the likelihood bounds and a matching noise analysis uniform in the marginal. We give more specific comparisons where the methods enter.

\section{A finite comparison for stationary sums}\label{sec:records}

We first give the record calculation on a finite row. In later sections we use both the rough estimates and their linear error as $C$ decreases to one. There is a shorter Markov route in its own setting. For centered functions of Markov states with transition laws minorizing the corresponding marginal laws by a factor $a>0$, the variance divided by the sum of the site variances lies between $a/(2-a)$ and $(2-a)/a$ when the denominator is positive \cite[Proposition 13]{Pel}, \cite[(3.4)]{MPP}. Thus $a=e^{-x}$ already gives linear error in $x$ there, even for time-dependent transitions. Taking all pasts as states in a general process retains overlapping information and need not preserve that minorization.

\begin{theorem}\label{thm:finite}
Let $X_i$ be a stationary centered real row of length $n$ with adjacent factor $C$ and $Q_0=\E X_1^2<\infty$. Put $S_k=\sum_{i=1}^k X_i$, $S_0=0$ and $V_n=\E S_n^2$. Then
\begin{align}
 L(C)nQ_0\le V_n\le U(C)nQ_0,\qquad
 \E\max_{k\le n}|S_k|^2\le K_C nQ_0,\label{eq:finite}\\
 U(C)=(2C-C^{-1})C^4,\qquad
 L(C)=\max\left\{(2/C-C)C^{-4},\frac{C^{-5}}{16C^2+16}\right\}.\nonumber
\end{align}
Both variance constants tend to one as $C\downarrow1$.
\end{theorem}

\begin{proof}
On a length-$n$ path let $M_n=\max_{k\le n}S_k$ and $R_n=M_n-S_n$. The latter is the maximum for the dual path with increments $-X_n,\ldots,-X_1$. Let $\alpha_i,\beta_i$ be the successive increases of these two running maxima, each read from its own starting end. Stationarity and $\E M_k=\E R_k$ at each length give $\E\alpha_i=\E\beta_i=:a_i$. Write
\[
 D_n=\E\sum_{i=1}^n(\alpha_i^2+\beta_i^2),\qquad
 T_n=\sum_{\substack{i,j\ge1\\i+j\le n}}a_i a_j .
\]

\emph{An energy identity.}
Rank the vertices lexicographically by $(S_i,i)$. Let $l_i,r_i$ be the height differences from vertex $i$ to the nearest higher-ranked vertex on its left and right, respectively, setting a missing difference to zero. Thus the left search is strict and the right search weak in height. Pathwise,
\begin{equation}\label{eq:delete}
 \sum_{i=1}^n X_i^2
 =\sum_{i=1}^n(\alpha_i^2+\beta_i^2)+2\sum_{i=0}^n l_i r_i .
\end{equation}
Indeed delete vertices having both neighbors of higher rank on the two sides, in order of increasing rank. At deletion the specified neighbors are adjacent to the vertex. Every intervening vertex had lower rank and was enclosed by two higher ones. The squared edge energy decreases by
$l_i^2+r_i^2-(l_i-r_i)^2=2l_i r_i$. The survivors are the weak records from the left and strict records from the right, meeting at the last maximizer. Their nonzero edge heights from the two ends are exactly the increases of the two maxima. This proves \eqref{eq:delete} including ties.

\emph{Counting heights at a cut.}
Use weak ascending records for the forward walk and strict ones for the dual. Write $A_i,B_j$ for the probabilities of final records in these conventions and $A_0=B_0=1$. Splitting at the last maximum gives
\begin{equation}\label{eq:partition}
 \sum_{i+j=k} A_iB_j\ratio C 1 .
\end{equation}
Indeed the prefix ends at a weak record, and every nonempty prefix sum of the suffix is strictly negative. The latter is the dual final strict record test. Before product comparison the events partition path space.

Write $\widehat S$ for dual sums and define the two first-ascent contributions by
\[
 h_u=\E[S_u\ind_{\{S_u\ge0,\ S_k<0\ (0<k<u)\}}],\quad
 g_v=\E[\widehat S_v\ind_{\{\widehat S_v>0,\ \widehat S_k\le0\ (0<k<v)\}}].
\]
In \eqref{eq:delete} the right search uses the first forward ascent and the left search the first dual ascent, both starting at the cut. For epochs $u,v\ge1$ the possible cuts are $v\le i\le n-u$. The products of the heights with their epoch indicators are nonnegative and use adjacent disjoint words. Thus
\begin{equation}\label{eq:placement}
 nQ_0-D_n\ratio C
 2\sum_{\substack{u,v\ge1\\u+v\le n}}(n-u-v+1)h_u g_v .
\end{equation}
On the other hand, splitting at the preceding record, including time zero, gives
\[
 a_i\ratio C\sum_{p<i} A_p h_{i-p},\qquad
 a_j\ratio C\sum_{q<j} B_q g_{j-q}.
\]
On a path the preceding record and the first ascent on the remaining segment give exactly the final increase. A final weak tie contributes zero. Multiplying the two comparisons and summing over $i+j\le n$, use \eqref{eq:partition} at each $p+q=0,\ldots,n-u-v$. This recovers the placement weight in \eqref{eq:placement} and proves
\begin{equation}\label{eq:energy}
 2T_n\ratio{C^4} nQ_0-D_n .
\end{equation}

\emph{Returning to the terminal value.}
If $\alpha_i\beta_j>0$, every maximum occurs between $i$ and $n-j$. For $i+j\le n$ the two factors depend on disjoint stretches. Also on $\{\alpha_i>0\}$ all subsequent rises are exactly those of the fresh suffix. Thus for $i,j\ge1$ with $i+j\le n$,
\[
 \alpha_i\alpha_{i+j}=\alpha_i(\alpha_j\circ\shift^i),\qquad
 \E[\alpha_i\alpha_{i+j}]\ratio C a_i a_j .
\]
Here $\alpha_j$ on the right is the rise at time $j$ of a walk started at zero. Applying the comparison also in the dual orientation gives
\[
 \E M_nR_n\ratio C T_n,\qquad
 \E(M_n^2+R_n^2)-D_n\ratio C 4T_n .
\]
Since $S_n=M_n-R_n$, the lower and upper bounds on $V_n-D_n$ are $(4/C-2C)T_n$ and $(4C-2/C)T_n$. Equation~\eqref{eq:energy} gives the claimed upper bound and the first lower bound when its coefficient is positive.

For a lower bound at every $C$, comparison with independent centered pieces gives $V_j+V_{n-j}\le CV_n$. After a first crossing of $u>0$ at $j$, the conditional remaining second moment is at most $CV_{n-j}\le C^2V_n$. For $u\ge\sqrt8 C\sqrt{V_n}$ it follows that
$\Prob(M_n\ge u)\le2\Prob(S_n\ge u/2)$. Integrating yields
$\E M_n^2\le(8C^2+8)V_n$, also for the dual and the negative walk. As $\E(M_n^2+R_n^2)\ge C^{-5}nQ_0$ by \eqref{eq:energy}, we obtain the second lower bound and the absolute maximal estimate. When $V_n=0$ the split at one letter already gives $Q_0=0$.
\end{proof}

\subsection{A finite flat-top estimate}
Let $Q=\Var X_1$, $V_j=\Var S_j$, $V_0=0$, $v_j=V_j/j$ for sums of a real site score, always centered when taking moments. Divide $n=qm+t$ into $q$ full cells of length $m$ and a last piece of length $t<m$. Define
\begin{equation}\label{e:P}
 n P_{m,n}=qV_m+V_t+(q-1)(V_{2m}-2V_m)+V_{m+t}-V_m-V_t .
\end{equation}
Omit terms with zero coefficient before evaluating a variance outside the row. Set $P_{0,n}=Q$.

\begin{proposition}\label{p:grid}
For $0\le m<n$ under \eqref{eq:qb},
\begin{equation}\label{e:grid}
 |v_n-P_{m,n}|\lesssim h(m+1)Q .
\end{equation}
The error is zero if $n\le2m$, and unused envelope entries may be set to zero. For an infinite stationary process with $h(k)\to0$, $v=\lim v_n$ exists. With $P_0=Q$ and $P_m=2v_{2m}-v_m$ for $m\ge1$,
\begin{equation}\label{e:flat}
 |v-P_m|\lesssim h(m+1)Q,\qquad
 |P_{m,n}-P_m|\lesssim (m/n)Q\quad (1\le2m\le n).
\end{equation}
\end{proposition}
\begin{proof}
Both $U(e^x)-1$ and $1-L(e^x)$ in Theorem~\ref{thm:finite} are $O_H(x)$ on $[0,H]$. This proves the case $m=0$. On a stationary grid of equal cells separated by at least $m$ omitted sites, replacing the variance of their total by the sum of variances therefore costs at most $K_H h(m+1)$ times that sum. Each cell can carry the same arbitrary square-integrable function of its word.

Let $Z_i$, $i=0,1,2$, total the full cells by residue modulo three. Use
\[
 \Var\Big(\sum_i Z_i\Big)=\sum_{i<j}\Var(Z_i+Z_j)-\sum_i\Var Z_i .
\]
Each two-class pattern consists of adjacent pairs separated by $m$ omitted sites, with at most two detached end cells. Each one-class pattern omits $2m$ sites between cells. Use the grid estimate on the complete patterns. In a two-class pattern the detached cells are separated from the rest and each other by at least $m$ omitted sites. By \eqref{e:pair} each resulting cross term costs $O_H(h(m+1)nQ)$ since the grid estimate and Theorem~\ref{thm:finite} bound each variance by $O_H(nQ)$. Every full cell variance occurs twice positively and once negatively, and each neighboring covariance is counted with coefficient two. Include the last short cell and its covariance with its neighbor exactly. Its covariance with the remaining prefix obeys the same bound. This is precisely \eqref{e:P} after division by $n$.

The end estimate in \eqref{e:flat} follows by subtraction in \eqref{e:P}, using $V_j\lesssim jQ$. At fixed $m$ all cluster values of the bounded sequence $v_n$ therefore lie within $K_H h(m+1)Q$ of $P_m$. Sending $m$ to infinity proves existence and the bias bound.
\end{proof}

\begin{corollary}[Explicit intervals]\label{c:interval}
For an infinite stationary source and $m\ge1$ set $c=e^{h(m+1)}$, $d=e^{h(2m+1)}$. Every cluster value $v'$ of $v_n$ satisfies
\[
 2L(c)v_{2m}-U(d)v_m\le v'\le2U(c)v_{2m}-L(d)v_m .
\]
For a finite row of length $n\ge3m$ set $U_0=U(C)$ and $\eta_c=\max(U(c)-1,1-L(c))$. Then
\[
 |v_n-P_{m,n}|\le Q\big[3U_0\eta_c+(4U_0^2+U_0)(c-1)\big].
\]
One can replace $L(x),U(x)$ in the infinite interval by $x^{-5},x^5$, respectively, by Corollary~\ref{c:gaussian} below.
\end{corollary}
\begin{proof}
In the three pair grids the complete cells have length $2m$ and factor $c$. Each grid occupies asymptotic fraction $2/3$. Each subtracted grid occupies fraction $1/3$ with factor $d$. At fixed $m$ the detached ends cost $O_H((m+\sqrt{mn})Q)$ in the unnormalized variance by Cauchy--Schwarz. Apply Theorem~\ref{thm:finite} with opposite bounds on the added and subtracted grids and pass to the limit.

In the finite calculation all complete grids together occupy at most $3n$ sites with multiplicity. Each constituent cell has variance at most $U_0 Q$ times its length, giving the first error term since all grid factors are at most $c$. In each two-class pattern there are at most three pieces, a complete grid and up to two detached cells. Their individual variances are bounded by $U_0^2 Q$ times their occupied lengths. Each doubled cross covariance costs at most $c-1$ times the sum of the two variances, by \eqref{e:pair}. Each piece is used at most twice and the three patterns occupy at most $2n$ sites. The final short piece against the prefix before its neighbor costs at most $(c-1)U_0 nQ$. Dividing by $n$ proves the claim.
\end{proof}

Writing $\gamma_k=\Cov(X_1,X_{1+k})$, the weight on $2\gamma_k$ in $P_m$ is one through $m$, then $2-k/m$ through $2m$, then zero. These trapezoidal weights and the associated two-width estimator occur in spectral and batch estimation \cite{PR,LF}. The point of \eqref{e:flat} is the signed tail bound without summability. For example the elementary bound $2(\E|X_1-\E X_1|)^2\sum_{k<n}(e^{h(k)}-1)$ on $|v_n-Q|$ can grow linearly on a plateau.

\section{The sharp variance change for a prescribed marginal}\label{s:extreme}
Quantile bounds for covariances and sums under absolute mixing go back in particular to Rio \cite{Rio}. Bradley \cite{BradRates} constructs stationary sequences with comparable relative and absolute mixing rates under a log-convexity condition. Here each cut constrains many pairs at once. We optimize over stationary laws with a prescribed marginal, allowing jumps in the relative bound. For a law $\mu$ with finite variance $Q$, define
\[
 J_r=J_r(\mu)=\frac{1}{r}\left(\E\left|\sum_{i=1}^r(X_i^*-\E X_i^*)\right|\right)^2,\qquad J_0=0.
\]
For $n\ge2$ take $a_l=2^{-l}h(1)$, $l\ge0$, and
\[
 R_l=\max\{1\le k<n:h(k)\ge a_l\},\qquad
 \bis_n=\sum_{l\ge0}a_l J_{R_l}.
\]
Use an empty list for $h(1)=0$. Retain repeated radii. In particular $\sum_{R_l\ge k}a_l$ lies between $h(k)$ and $2h(k)$ for $1\le k<n$.

\begin{theorem}\label{t:extreme}
For each sign separately,
\begin{equation}\label{e:extreme}
 \sup_P \ \pm(v_n-Q)\asymp\bis_n .
\end{equation}
The upper bound covers all stationary rows with marginal $\mu$ and \eqref{eq:qb}. For the lower bound one can restrict to stationary processes on the integers with this marginal and envelope and independence across every separation at least $n$.
\end{theorem}

\subsection{Independent sums and the upper estimate}
For independent $X,X'$ with law $\mu$ put $D=|X-X'|/2$. Write $D=d(U)$ with $d$ its decreasing quantile and $U$ uniform on $(0,1)$, randomizing ties by an independent uniform. This representation is symmetric in the pair. Let
\begin{equation}\label{e:J}
 A_r=\int_{1/r}^1 d(u)^2\,du,\qquad B_r=\int_0^{1/r}d(u)\,du,\qquad
 J_r\asymp A_r+rB_r^2 .
\end{equation}
The last comparison is a classical independent-sum estimate. Apply the independent disjointification principle of Johnson and Schechtman \cite{JS} to the symmetric half-differences, or take $L^1$ and $\ell^2$ in Montgomery-Smith \cite[Theorem 1 and (1)]{MSmith} after introducing signs. The decreasing rearrangement of the disjoint copies is $d(u/r)$ on $(0,r)$. Its first unit contributes $rB_r$ in first norm, and the remainder contributes $\sqrt{r A_r}$ in second norm. Here is a direct proof. Symmetrization by Jensen and the triangle inequality, then independent signs, compare $\sqrt{rJ_r}$ with $\E(\sum D_i^2)^{1/2}$ for independent copies. Indeed a linear sum of fair signs has fourth moment at most three times the square of its second moment, so interpolation compares its first and second norms. Splitting at $1/r$ gives the upper bound $\sqrt{rA_r}+rB_r$. Exactly one observation in the top interval pays $rB_r(1-1/r)^{r-1}$, using factor one at $r=1$. Off that interval $D\le rB_r$. If $(rB_r)^2\le rA_r$, the sum of squares with the top interval zeroed has mean $rA_r$ and second moment at most $2(rA_r)^2$. The second moment method gives the missing lower bound. Otherwise the top interval already suffices.

For $1\le s\le r$ this implies
\begin{equation}\label{e:group}
 J_s\lesssim J_r,\qquad J_r\le4(r/s)J_s,\qquad J_r\le Q .
\end{equation}
For the first split $B_s$ at $1/r$ and apply Cauchy--Schwarz. For the second group independent sums into pieces of length $s$ and a remainder, whose first norm is at most that of a full piece by Jensen.

We claim for $0\le m<r<n$ that
\begin{equation}\label{e:tel}
 |P_{r,n}-P_{m,n}|\lesssim h(m+1)J_r .
\end{equation}
Decompose $X-\E X=Y+Z$ with $Y=\E[(X-X')\ind_{\{U>1/r\}}\mid X]$. Both parts are centered, $\E Y^2\le4A_r$ and $\E|Z|\le2B_r$. For the $YY$ terms apply \eqref{e:grid} twice. The two cell rules agree on the diagonal and through lag $m$. At each site the partners on either side kept by either rule form an interval of length at most $2r$ on that side. Their difference leaves only a bounded number of signed intervals at distances at least $m+1$. For each term with a $Z$ endpoint, pair that endpoint with a whole interval sum of $Y$ or $Z$. By \eqref{e:pair} and Theorem~\ref{thm:finite} the cost per site is bounded by
\[
 K_H h(m+1) B_r(\sqrt{r A_r}+rB_r).
\]
Use both orientations for mixed terms and sum ordered pairs for $ZZ$. Divide by $n$ and apply \eqref{e:J}. This proves \eqref{e:tel}. Telescope from zero through the radii. Each increase after the first uses $h(R_{l-1}+1)\le2a_l$. Beyond the last distinct radius all remaining covariances vanish. This proves the upper half of Theorem~\ref{t:extreme}.

\subsection{Likelihood comparisons for local changes of law}\label{s:local}
We record the details of the common construction. All starts, labels and other auxiliary data are stationary on the integer line. In one version, propose starts independently with probability $1/L$ for $L\ge2$ and accept a proposal preceded by $L$ proposal-free sites. Accepted intervals of length $L$ are disjoint and have start density $(1-1/L)^L/L\asymp1/L$. Given the auxiliary data, on each accepted interval multiply the independent reference law by a density $1+\theta K$, where $|K|\le1$ and the reference mean of $K$ is zero. Disjoint factors define a probability law by sampling each group separately. We also use this with signs as the reference variables and supports of the factors disjoint \emph{conditional on the auxiliary data}. A product of two centered tests on separate halves gives the familiar Sarmanov form \cite{Sarm} and preserves both half laws.

For a finite observation the conditional likelihood relative to the independent reference equals the product of the factors averaged over their own missing variables. This follows by integrating one disjoint support at a time. Every such factor lies between $1-|\theta|$ and $1+|\theta|$. To compare two windows ending at 0 and starting at $k$, split the iid auxiliary inputs at $\lfloor k/2\rfloor$. For the left history retain those at or to the left of the split and complete the right independently. For the right history do the reverse with another independent completion. These histories are independent and retain the original data at observed sites. Evaluate the original likelihood and the product of the two single-window likelihoods on this coupling, against the same visible reference variables.

A factor meeting a window uses inputs within $2L$ of a point of contact, including the proposals. Its entire input interval has diameter at most $2L-1$. For $k>4L$ every relevant factor agrees and none connects the windows. For $k\le4L$, any disagreement requires a start within $O(L)$ of the split, including a factor meeting both windows. In each history there are only a bounded number of these by spacing. For $|\theta|\le1/2$ the log cost is $O(|\theta|)$. Integration gives the unconditional comparison, also after any sitewise projection. With multiple such scales on disjoint conditional supports, the log costs add. For a one-step alternative, iid fair left and right labels select adjacent pairs labeled left then right. A tilt preserving each endpoint integrates out unless both are seen. Internal pairs are determined within each window. There is at most one crossing at $k=1$ and none later.

\subsection{Simultaneous lower bounds}
At each site start with independent copies of $(X,X',U)$ and output
\[
 M_i+D_i\sigma_i,\qquad M_i=(X_i+X'_i)/2 .
\]
A fair sign conditional on the pairs, ranks and auxiliary locations gives exactly $\mu$. The only off-diagonal covariance comes from the conditional sign products weighted by $D_iD_j$. Throughout choose one sufficiently small $\epsilon=\epsilon_H>0$. We construct three laws for each requested sign and take the one with the largest gain.

\emph{Short radii.} Use the adjacent matching of Section~\ref{s:local} and the sign density $1\pm\epsilon h(1)\sigma_i\sigma_{i+1}$. The signed gain is at least a constant times $\epsilon h(1)(\E D)^2$, including at $n=2$. This pays for all $R_l<32$ since $J_r\le4r(\E D)^2$.

For every remaining $l$, round $R_l$ down to a power of four $R=R(l)\ge16$. By \eqref{e:group} it suffices to pay for $J_R$. Retain the original amplitudes. Equal radii can be combined, so only finitely many scales are needed. The same arguments apply to any sublist.

\emph{Upper quantiles.} Give every site an iid fair role, source or target, common to all scales. Draw independent fair source signs. At radius $R$ set $s=R/8$ and call site $i$ eligible if $U_i\le1/R$. An eligible target $i$ qualifies if among its $2s$ immediate predecessors there is just one eligible site, a source $j(i,l)$ at distance in $(s,2s]$. Given these data and the source signs draw target signs independently with means
\begin{equation}\label{e:mean}
 z_i=\pm\epsilon\sum_{l:\ i\ {\rm qualifies}}a_l\,\sigma_{j(i,l)} .
\end{equation}
The means have modulus at most $2\epsilon H\le1/2$. Averaging the source signs restores fairness.

For a cut at $0,k$ keep the original inputs through zero for the left word. In the computation for the right word replace the inputs through zero by an independent past, retaining all positive-time inputs including source signs. These are the two independent histories for the product law, since the left output uses no positive-time inputs. The left likelihood is unchanged. At one scale a right target can change its contribution only in $[k,2s]$ and must qualify in at least one history. Qualifying targets at that scale are separated by more than $s$, so at most four terms can change across both histories. The log of each conditional sign probability is 2-Lipschitz in its mean. Thus the total log cost is at most $K\epsilon\sum_{R_l\ge k}a_l\le2K\epsilon h(k)$ before integration. This proves the whole-window assertion, including exact independence if no scale reaches $k$.

Each possible distance contributes in the desired direction
\[
 \epsilon a_l B_R^2(1-1/R)^{2s-1}/4
\]
to the direct source-target covariance from that level, by the two roles, two ranks and intervening exclusions. All lags used have $1-k/n$ bounded below. Hence the direct gain in $v_n$ is $\gtrsim\epsilon\sum_l a_l R B_R^2$. Two targets sharing a source give a positive term even for the negative choice. Sum over the possible source displacements from a target at the origin, then the displacements of a distinct second target from that source. This includes sources outside the sample. At radii $R,R'$ there are at most $RR'$ choices and the common source has to pass both rank tests. Dropping the other exclusions, the total cost in $v_n$ is at most
\[
 K\epsilon^2\sum_{l,l'} a_l a_{l'}
 \frac{R B_R R' B_{R'}}{\max(R,R')}
 \le K\epsilon^2\Big(\sum_l a_l\Big)\sum_l a_l R B_R^2 .
\]
Here we used $\max(R,R')\ge\sqrt{RR'}$ and Cauchy--Schwarz. Decreasing $\epsilon$ absorbs the entire cost.

\emph{Remaining quantiles.} In increasing order of distinct rounded radii form disjoint bands $I_R=(1/R,1/R_{\rm prev}]$, starting at upper endpoint 1. Let $q_R=\int_{I_R}d(u)^2\,du$ and $a(R)$ be the first amplitude at that radius. Summing the geometric tail after each band's first appearance gives
\[
 \sum_l a_l A_{R(l)}\le2\sum_R a(R)q_R .
\]
Put $s=R/16$. If $(RB_R)^2>sq_R$, the preceding construction covers this band since $q_R<16RB_R^2$. On all other bands independently propose and accept intervals of length $3s$ as in Section~\ref{s:local}. In each such interval form $T_1,T_2$ by summing $D_i\sigma_i\ind_{\{U_i\in I_R\}}$ over its first and last thirds, respectively. Use fair signs tilted by
\[
 1\pm\epsilon a(R)\sgn(T_1)\sgn(T_2),\qquad \sgn(0)=0.
\]
No sign enters two supports. Each side keeps its conditional law. Since $4(3s)<R$, the log comparison in Section~\ref{s:local} costs at most $K\epsilon\sum_{R_l\ge k}a_l$. Under the reference law,
\[
 \E T_1^2=s q_R,\qquad
 \E T_1^4\le3(sq_R)^2+(RB_R)^2 s q_R\le4(sq_R)^2 .
\]
Consequently the cross covariance summed over both active thirds in one orientation is $\pm\epsilon a(R)(\E|T_1|)^2$ with magnitude $\gtrsim\epsilon a(R)s q_R$. Each pair has this sign by monotonicity of the sign of a weighted sum in each bit. Partial intervals therefore cause no loss. The expected number of complete intervals is $\gtrsim n/s$. Dividing by $n$ proves the required gain. All three constructions commute with shifts and are independent across separations at least $n$. Taking the largest of the three gains and using \eqref{e:J} proves Theorem~\ref{t:extreme}.\hfill$\square$

\subsection{When a single activation probability suffices}
For Bernoulli $p\le1/2$, $p>0$, $D$ equals $1/2$ with probability $2p(1-p)$ and otherwise vanishes. Thus $J_r\asymp p\min(1,rp)$ by \eqref{e:J}. Summing levels covering each lag gives, for either sign,
\begin{equation}\label{e:binary}
 \sup_P\ \pm(v_n/Q-1)\asymp p\sum_{k=1}^{\min(n-1,\lceil1/p\rceil)}h(k).
\end{equation}
Section~\ref{s:alt} gives a simpler simultaneous matching construction for bits.

Here is an explicit coefficient for the logarithm at inverse distance. Take $0<p<1/16$, $w=2Q$ and $0<\theta\le1/2$. In \eqref{e:mean} use $R=2^j$, $4\le j\le J=\lfloor\log_2(1/p)\rfloor$, $s=R/8$, positive coefficient $\theta/R$ and eligibility $D_i>0$ at every scale. This is a separate choice of levels, and the coefficient below refers only to this construction. The log comparison is bounded by $32\theta/k$ because at most four qualifications change per scale, each costing at most $4\theta/R$, and $\sum_{R\ge k}1/R\le2/k$. No two targets use a common source since any intervening eligible target would block that source. For $s<k\le2s$ the covariance is exactly
$\theta w^2(1-w)^{2s-1}/(16R)$, from the two roles, the two half-distances and the $2s-1$ exclusions. The bands are disjoint. Consequently
\[
 \frac{v}{Q}-1=\frac{\theta Q}{16}\sum_{j=4}^J(1-w)^{2^j/4-1},
 \qquad \lim_{p\downarrow0}\frac{v/Q-1}{p\log_2(1/p)}=\frac{\theta}{16}.
\]
Indeed the sum differs from its number of terms by $O(\sum_{j=4}^J p2^j)=O(1)$. For $v_n$ multiply each summand by $s^{-1}\sum_{k=s+1}^{2s}(1-k/n)_+$ by stationary covariance counting.

For comparison, let $h(k)=k^{-1/2}$ and $X=\xi\min(U^{-3/4},n^{3/4})$ with a fair independent sign $\xi$. For $1\le r\le n$ the largest of $r$ independent magnitudes is at least $r^{3/4}$ with probability at least $1-e^{-1}$. Averaging over its sign gives a lower bound of order $r^{3/4}$ for the first norm of the sum. The reverse bound follows from
\[
 r\int_0^{1/r} u^{-3/4}\,du+
 \Big(r\int_{1/r}^1u^{-3/2}\,du\Big)^{1/2}.
\]
Thus $J_r\asymp\sqrt r$ and $\bis_n\asymp\log n$ by $R_l=\min(4^l,n-1)$. Consider any iid flags of rate $q>0$ with independent base laws conditional on the individual flags and mixture marginal as given. Permit only disjoint pairs of successive active sites chosen from flags and fresh labels, with a product of bounded centered tests tilted by $O(h(k))$ at distance $k$. Conditional site means are unchanged. The active first-moment mass is at most $\int_0^q u^{-3/4}du$ by rearrangement. The change is therefore bounded by a constant times
\[
 \Big(\int_0^q u^{-3/4}du\Big)^2
 \sum_{k\ge1}(1-q)^{k-1} k^{-1/2}=O(1),
\]
using integral comparison with an exponential. Optimizing this particular class of matchings misses the logarithm.

\section{Information hidden by an exact window law}\label{s:oracle}
Let $h(k)\downarrow0$ on the integer line. Use the radii of Section~\ref{s:extreme} with no length restriction and define
\[
 D(t)=\sum_{R_l\ge t}a_l J_{R_l}.
\]
The sum converges since $J_r\le Q$. With only the marginal prescribed, the infinite-process version of Theorem~\ref{t:extreme} is
\[
 \sup_P\ \pm(v(P)-Q)\asymp D(1)
\]
for each sign, even restricting the lower bound to finitely dependent processes. Indeed the finite upper bound passes to the limit by dominated convergence over the levels. For the reverse inequality keep any finite initial list, use the constructions of Section~\ref{s:extreme} for that list and let the summation length go to infinity. The common-source bound includes all displacements, and all direct gains persist. Exhaust the list by taking suprema.

Now fix $\mu,h$ and suppose we are handed the entire distribution $P^{[b]}$ of $b$ consecutive letters. Write
\[
 \mathcal E_b=\inf_f\sup_P|f(P^{[b]})-v(P)|,\qquad
 \mathcal I_b=\{P:P^{[b]}=\mu^{\otimes b},\ P\text{ finitely dependent}\},
\]
restricting all laws here to stationary competitors under \eqref{eq:qb} with marginal $\mu$. Finite dependence means independence across all sufficiently large separations. In this noiseless problem we allow arbitrary decision functions on feasible input laws. For each such law $D_0$, let $\mathcal V(D_0)$ be the bounded set of compatible rates. Then
\[
 \mathcal E_b=\tfrac12\sup_{D_0}\diam\mathcal V(D_0).
\]
Indeed the midpoint of the infimum and supremum attains this bound pointwise and no decision can improve it. This differs from the extension question of constructing a stationary law with a given finite marginal, studied for instance in \cite{GKLS}. A single extension does not give the diameter. Our lower bounds also require the whole local law, beyond its list of covariances.

\begin{theorem}\label{t:oracle}
For $b\ge1$,
\[
 c_H D(128b)\le
 \tfrac12\big(\sup_{\mathcal I_b}v-\inf_{\mathcal I_b}v\big)
 \le\mathcal E_b\le C_H D(\lfloor b/2\rfloor+1).
\]
Each of $\sup_{\mathcal I_b}\pm(v-Q)$ separately dominates $c_HD(128b)$.
\end{theorem}
\begin{proof}
Set $m=\lfloor b/2\rfloor$. The local law gives $P_m$. Pass to the limit in \eqref{e:tel} for fixed radii. Telescope only through radii strictly above $m$, using $h(m+1)\le2a_l$ at the first such index. Equation~\eqref{e:flat} finishes the passage if the radii tend to infinity. If bounded, the last rule already includes all nonzero lags. The middle inequality follows because the input is identical on $\mathcal I_b$.

For the lower bounds take any finite initial segment of the levels with $R_l\ge128b$. After rounding, $R\ge32b$. In the band construction a $b$-window cannot meet both active thirds, so its conditional sign law is the reference product. In the construction \eqref{e:mean} the window contains no source used by one of its targets. Two targets there cannot use the same source at one radius by spacing. At unequal rounded radii the distance bands $(R/8,R/4]$ from a common source are separated by at least $b$, since the larger radius is at least four times the smaller. Integrating the disjoint sets of external source signs therefore restores independent fair signs on the whole window, conditional on all non-sign data. These data have independent site pairs and ranks, giving the exact iid law. All gain bounds survive as the summation length tends to infinity for a fixed list. Exhausting the list proves the assertion by suprema.
\end{proof}

\subsection{The first invisible lags}
At a hard cutoff the iid window is already as difficult, up to constants, as the worst possible observed distribution. To prove this we first compare a family of truncated moments. The comparison lets us use sums of products even when the observed windows have internal dependence.

\begin{lemma}\label{l:psi}
For $t>0$ put $\Psi_t(x)=x^2/(t+|x|)$. Let $S_l$ be a sum of centered square-integrable letters on a stationary row with common adjacent comparison, and $S_l^*$ the corresponding iid sum. Then
\begin{equation}\label{e:psi}
 \E\Psi_t(S_l)\lesssim \E\Psi_t(S_l^*)\qquad(t>0).
\end{equation}
For any stationary row of centered square-integrable $W_i$ with this comparison,
\begin{equation}\label{e:psi2}
 \E\left|\sum_{i=1}^q W_i\right|
 \lesssim \inf_{t>0}\{t+q\E\Psi_t(W_1)\}
 \asymp \E\left|\sum_{i=1}^q W_i^*\right|.
\end{equation}
\end{lemma}
\begin{proof}
The functions are even and convex, comparable to $\min(x^2/t,|x|)$, and $\Psi_t(cx)\le c^2\Psi_t(x)$ for $c\ge1$. Thus the value at a sum is at most twice the sum of the values for two summands. Subtract an independent copy of the entire row and divide by two. Jensen and these inequalities compare the original expected value to the symmetrized one in both directions, with absolute constants. Write the new letters as signed half-differences with magnitudes $D_i=d(U_i)$ as in \eqref{e:J}. Auxiliary tie uniforms are independent across sites. The enlarged difference row has factor at most $C^2$, and each sign separately is fair given its own magnitude and rank, using a fresh bit at zero.

Split at $U_i=1/l$. The sum from $U_i>1/l$ has second moment $O_H(l A_l)$ by Theorem~\ref{thm:finite}, so its expected $\Psi_t$ is $O_H(\Psi_t(\sqrt{l A_l}))$ by using both the linear and quadratic bounds. If $N$ sites are in the top interval $U_i\le1/l$, convexity and scaling bound the value for their sum by $N\sum_{U_i\le1/l}\Psi_t(D_i)$, also when $N=0$. By the upper pair bound its expectation is at most $(1+C^2)l\int_0^{1/l}\Psi_t(d(u))\,du$. Indeed in the expansion each other site costs at most $C^2/l$.

For the independent symmetrized row let $R=(\sum_i D_i^2)^{1/2}$. Conditional on the magnitudes, independent signs and the fourth moment bound give a fixed positive probability of absolute sum at least $R/2$ when $R>0$. Hence the expected $\Psi_t$ dominates a constant times $\E\Psi_t(R)$. Exactly one top rank pays at least a constant times $l\int_0^{1/l}\Psi_t(d(u))\,du$, which also dominates $\Psi_t(l B_l)$ by Jensen. If $(lB_l)^2\le l A_l$, the second moment argument of \eqref{e:J} pays for $\Psi_t(\sqrt{l A_l})$ as well. In the other case $\Psi_t(l B_l)$ suffices. This proves \eqref{e:psi}.

For \eqref{e:psi2} first consider independent centered $W_i^*$ and let $A_q,B_q$ now refer to their marginal. Choose $t=\sqrt{q A_q}+qB_q$, omitting the trivial zero case. Symmetrize a single $W_1$ by Jensen and split the half-distance at rank $1/q$. Then
$q\E\Psi_t(W_1)\le4q(A_q/t+B_q)\le 8t$, and $t\asymp\E|\sum W_i^*|$ by \eqref{e:J}. Conversely one needs the upper estimate of the sum for \emph{every} $t$. Split $W_i$ at $|W_i|=t$ and center both parts separately. The small part costs at most $K_H\sqrt{qt\E\Psi_t(W_1)}$ by the variance comparison. The large part costs at most $4q\E\Psi_t(W_1)$ in first norm. The arithmetic-geometric mean inequality proves the required bound, also in the iid case.
\end{proof}

\begin{theorem}[Hard cutoff]\label{t:edge}
Let $h(k)=a\ind_{\{k\le R\}}$, $0<a\le H$. For either sign the supremum of $\pm(v-Q)$ over $\mathcal I_b$ is zero for $R<b$, and is of order $aJ_R$ for $R\ge2b-1$. In the range $b\le R\le2b-1$, put
\[
 w=R-b+1,\qquad e=\max(1,\lfloor w/4\rfloor),\qquad
 q=\max(1,\lfloor b/(4e)\rfloor),\qquad d=qe .
\]
With $U_i,V_i$ mutually independent, each distributed as a centered iid $e$-sum from $\mu$,
\begin{equation}\label{e:edge}
 \sup_{\mathcal I_b}\ \pm(v-Q)\asymp
 \frac{a}{b}\E\left|\sum_{i=1}^q U_iV_i\right|.
\end{equation}
For fair bits this is of order $a\sqrt{w/b}$. In all ranges $\mathcal E_b$ has the same order as these extrema, with exact recovery for $R<b$.
\end{theorem}

\begin{proof}
For an arbitrary observed law the covariances $\gamma_k$ for $k<b$ are known. Since $v=Q+2\sum_{k=1}^R\gamma_k$, that suffices for $R<b$. For $1\le w\le b/2$ take two adjacent centered $b$-words $(X_i),(Y_j)$, indexed from 1 within each, and put $q'=\lfloor b/(2w)\rfloor$. In the $i$th consecutive length-$2w$ tile of the two words let $L_i$ be the sum on the first $w$ sites of the left tile, $R_i'$ the sum on all $2w$ sites of the right tile. Define $Z=\sum_{i=1}^{q'}L_i R_i'$. For each lag $b+j$, $0\le j<w$, every left site used has a partner in the corresponding right tile. For lag $b-j$, $1\le j<w$, there are $w-j$ pairs per tile. Thus
\begin{equation}\label{e:head}
 \frac{\E Z}{q'w}
 =\sum_{j=1}^{w-1}(1-j/w)\gamma_{b-j}
 +\sum_{j\ge0}p_w(j)\gamma_{b+j},\qquad
 p_w(j)=\min(1,(2-j/w)_+).
\end{equation}
Covariances beyond the cutoff are zero. The estimate
\begin{equation}\label{e:estimate}
 Q+2\sum_{k=1}^{b-1}\gamma_k-2\sum_{j=1}^{w-1}(1-j/w)\gamma_{b-j}
\end{equation}
uses only the observed law and has absolute error $2|\E Z|/(q'w)$. Indeed, the omitted part of the known sum is the first term of \eqref{e:head}, with the same sign as the unknown sum in the error. At the iid window the estimate returns $Q$.

Write $\E_\otimes$ for expectation with the two words independent, keeping their internal laws. Then $\E_\otimes Z=0$ and the adjacent cut bounds $|\E Z|$ by $O_H(a)\E_\otimes|Z|$. Under the product the variables $L_i R_i'$ form a centered stationary row with adjacent factor at most $C^2$, since they use disjoint aligned tiles in two independent copies. Use the first inequality of \eqref{e:psi2}. In its one-site term we may replace each of the two independent factors by an iid letter sum at cost $O_H(1)$ by \eqref{e:psi}, conditioning on the other and using $\Psi_t(cx)=|c|\Psi_{t/|c|}(x)$ for $c\ne0$. Apply the second comparison of \eqref{e:psi2} to the resulting marginal. Thus
\[
 \E_\otimes|Z|\lesssim \E\left|\sum_{i=1}^{q'} S_{w,i}^*\,\widetilde S_{2w,i}^*\right|
 \lesssim \E\left|\sum_{i=1}^q U_i V_i\right|,
\]
where all starred sums are independent. For the last step break each sum into pieces of at most $e$ letters, expand and use the triangle inequality. Each length gives a bounded number of pieces since $w/e\le7$. Split the index set into boundedly many batches of at most $q$ since $qe\asymp b$ and $q'w\asymp b$. Pad each piece and batch by fresh centered letters and independent products by conditional Jensen. This proves the upper bound for every observed law.

For $w>b/2$ and also for $R\ge2b-1$ simply return $Q$. Theorem~\ref{t:extreme} at increasing lengths bounds the error by $O_H(aJ_R)$. When $b/2<w\le b$, one tile gives $\E|\sum U_iV_i|\ge eJ_e$ by Jensen, and $R/e$ is bounded, so \eqref{e:group} suffices. For fair bits the expectation in \eqref{e:edge} is of order $e\sqrt q$. Indeed each independent product has variance $e^2/16$ and fourth moment at most nine times its squared variance by the linear sign inequality twice. Expanding the fourth power of their centered sum and interpolating proves the claim.

\emph{One group of matched tiles.} Use the independent midpoint, half-distance and rank data of Section~\ref{s:extreme} and iid fair source and target roles. Propose starts independently with probability $1/(2d)$, accepting after $d$ empty predecessors. For each accepted start $z$ let $G=[z,z+d-1]$ and partition $G$ into $q$ consecutive tiles $I$ of length $e$. Match each to $I'=I+b+e-1$. The source intervals of different groups are disjoint, as are their translates. Roles prevent any overlap of sign supports between the two types. Every matched distance lies in $[b,b+2e-2]\subseteq[b,R]$. On fair signs use one factor per group,
\[
 1\pm\epsilon a\,\sgn(T_G),\qquad
 T_G=\sum_{I\subset G}
 \left(\sum_{i\in I,\ {\rm source}}D_i\sigma_i\right)
 \left(\sum_{j\in I',\ {\rm target}}D_j\sigma_j\right),
\]
where the outer sum is over the partition. Reversing all source signs centers the test.

\emph{Marginalization and separation.} Denote the auxiliary inputs (proposals, roles, pairs and ranks) by $\mathcal A$ and the disjoint sets of sign indices by $D_G$. For a finite observed set $O$, use the reference measure on $\mathcal A$ and the signs in $O$. Its likelihood multiplier is exactly
\[
 L_O(\mathcal A,\sigma_O)=
 \prod_{G:D_G\cap O\ne\varnothing}
 \left(1\pm\epsilon a\,
 \E_*\big[\sgn(T_G)\mid\mathcal A,\sigma_{D_G\cap O}\big]\right).
\]
Here the integral is over the unobserved signs in that group. This follows by disjointness under the conditional product law. To recover the probability of an output event multiply by its indicator and integrate over \emph{all} the reference inputs. Group factors can still depend on common proposal or role information. Call a tile visible on both sides if an observed source in $I$ and an observed target in $I'$ occur. For a group with no such tile, reverse one entirely unobserved side of \emph{each} tile. A zero product stays zero. This single measure-preserving change negates the whole statistic and fixes the observations, so the factor averages to one. It follows that the $b$-law is exactly iid.

At a cut $0,k$ with $k>R$ a visible match is internal to one of the windows. A group with a left match must start at $z\le-b$ and uses inputs only through $z+d+b+e-2\le d+e-2$. A group with a right match must start at $z\ge k-d+1$ and uses no proposals or site inputs before $k-2d+1$. These ranges are disjoint, since $d\le b/4$ for $b\ge4$ and $d=e=1$ for smaller $b$. The left range ends before the right observations and the right range starts after the left observations. In particular a group cannot have both types of match. To evaluate the left likelihood one need inspect only candidate starts with a possible left match and their inputs in the left range, including unobserved magnitudes. The right likelihood has the analogous description. All other factors integrate to one. In particular every relevant left factor has exactly the same sign integral for the joint observation as for the left observation alone, and likewise on the right. Hence $L_{L\cup R}=L_L L_R$ at this cut (here $L,R$ denote windows). The multipliers times the respective output indicators are measurable on independent sets of inputs, including the respective observed midpoint and role data. Integration gives the exact product.

For $k\le R$ use the independent completions of Section~\ref{s:local}. A start uses inputs in $[z-d,z+d+b+e-2]$. Disagreement requires this interval to straddle the split. At most $O(1+(b+e)/d)=O(1)$ accepted starts in each history qualify. Every partial average stays between $1-\epsilon a$ and $1+\epsilon a$. Taking $\epsilon$ sufficiently small proves \eqref{eq:qb}.

\emph{Gain.} Reversing both sides of a single tile preserves the density and kills correlations between different tiles. A whole source side or target side retains independent fair signs by integrating the opposite side. Thus the summed covariance for one group, counting one orientation, is exactly $\pm\epsilon a\,\E|T_G|$ under the reference expectation. Jensen over roles keeps at least one fourth of the unthinned first moment, since the two sites of each product are distinct. Each $D_i\sigma_i$ then has the law of half a difference of independent letters. Conditional Jensen over the subtracted copies retains at least another fourth of $\E|\sum U_iV_i|$. Multiply by twice the start density, of order $1/d$, to obtain \eqref{e:edge}. This multiplication follows by summing the finite-lag covariances per site over start offsets, or by counting full groups in a growing interval and discarding a bounded boundary.

The two signs at a common observed law give the lower bound for $\mathcal E_b$ by half the diameter of the compatible values. At $w=b$ the right side of \eqref{e:edge} is comparable to $aJ_{2b-1}$ by the one-tile lower bound, \eqref{e:group} and the proved upper estimate. For $2b-1\le R<128b$ keep that construction and use \eqref{e:group} again. At $R\ge128b$ use Theorem~\ref{t:oracle} with the single plateau.
\end{proof}

\subsection{A decreasing bound past the window}
\begin{theorem}\label{t:moving}
For a finite-variance marginal take $0<a\le H$, $\beta>0$, and
\[
 h(k)=a\ (k\le b),\qquad h(b+j)=a(j+1)^{-\beta}\ (0\le j<b),
 \qquad h(k)=0\ (k\ge2b).
\]
Put $m=\lceil b^{1/(2\beta+1)}\rceil$, $\zeta=\beta/(2\beta+1)$. For either sign,
\[
 c_{H,\beta} a J_m b^{-\zeta}
 \le\sup_{\mathcal I_b}\ \pm(v-Q)
 \le 2\mathcal E_b\le C_{H,\beta}a Q b^{-\zeta}.
\]
In particular for fair bits both the hidden change and the worst exact-law error have order $a b^{-\zeta}$. For every fixed nonconstant marginal they have order $a Q b^{-\zeta}$ as $b\to\infty$.
\end{theorem}
\begin{proof}
First take $b$ large enough in terms of $\beta$ that $m\le b/16$. Use \eqref{e:estimate} at $w=m$. The term $|\E Z|/(q'm)$ in \eqref{e:head} is bounded by $K_H a Q\sqrt{m/b}$, since under the product law the variance of the sum of $q'$ tile products is $O_H(q'm^2Q^2)$ by Theorem~\ref{thm:finite} on the paired grid and on each tile. We need the remaining weighted sum with coefficients $1-p_m(j)$, $0\le j<b$.

Telescope the weights by doubling $L=m,2m,4m,\ldots$ until the new width $2L$ is at least $b$. For $j\ge0$, writing $\tau_L(x)=(1-|x|/L)_+$, we have
\[
 p_{2L}(j)-p_L(j)=\tau_L(j-2L)+\tfrac12\tau_L(j-3L).
\]
Indeed both sides vanish up to $L$, rise linearly to one at $2L$, then decrease linearly to zero at $4L$. A tent centered at $c=2L$ or $3L$ gives precisely the covariance of two length-$L$ sums with starts separated by $b+c$, divided by $L$. Its leftmost possible lag is $b+c-L+1\ge b+L+1$. By \eqref{e:pair} and Theorem~\ref{thm:finite} each contribution is at most $K_H Q h(b+L+1)$ in absolute value. The geometric sum is $O_{H,\beta}(a Q m^{-\beta})$. This proves the upper bound for any observed law. At the iid window the estimator equals $Q$, and the inequality with $2\mathcal E_b$ follows also by comparing to the independent process.

For the lower bound take $e=m$, $q=\lfloor b/(8e)\rfloor$ and $d=qe$. Use the same groups and translates as in Theorem~\ref{t:edge}. Give each site two independent reference slots, source and target, each carrying a midpoint, half-distance and sign as in Section~\ref{s:extreme}. Output one slot by an independent fair selector. No slot is used twice. In each matched tile sum $D_i\sigma_i$ on its source slots and on the translated target slots separately. Use a fresh independent fair bit as the sign of a zero sum, one such bit per side. Write $W_j$ for the product of the two resulting signs on tile $j$. Use one density per group,
\[
 1\pm\epsilon a\,\sgn\Big(\sum_{j=1}^q W_j\Big),
\]
where the outer sign at zero is zero. Given all magnitudes, midpoints and proposals the $W_j$ are independent fair signs under the reference law. Tie bits are integrated as hidden sign variables, never fixed as part of these data. Each side sign is independent of the absolute value of its sum by reversal, including reversal of the tie bit. The reversals in Theorem~\ref{t:edge} now give zero covariance outside matched tiles and the exact iid $b$-law even on both slots. The tilt leaves each slot sign conditionally fair after integrating the opposite side, so midpoint terms cancel. With $S_q^{\rm fair}$ a sum of $q$ fair signs and $T_e$ an independent reference sum of $e$ signed half-distances, the signed total gain per group in one orientation before selection is
\[
 \epsilon a\,(\E|T_e|)^2\,\E|S_q^{\rm fair}|\asymp\epsilon a eJ_e\sqrt q .
\]
Indeed after averaging magnitudes the sum of the products of the two side sums times the test has expectation $(\E|T_e|)^2\E|\sum W_j|$. Use symmetrization for the first factor. Selection costs $1/4$ in covariance and the start density gives order $\epsilon a J_e/\sqrt q$ per site.

For $k\le b$ the same bounded count of changed factors suffices, since $b/16\le d\le b/8$. For $k>b$ a group with an internal match on the left uses inputs only through $d+e-2<k/2$, and on the right only from $k-2d+1>k/2$. Such factors are unchanged by midpoint completion in both directions and cannot also bridge the separation. A bridging tile must have source start in $[k-b-2e+2,0]$. Indeed if the tile starts at $z'$, it must have $z'\le0$ and $z'+b+2e-2\ge k$. The interval has fewer than $2e$ integer points and tile starts are spaced by $e$ within a group. Thus at most two tiles per group bridge, and only boundedly many accepted groups can bridge by their start spacing. In such a group the factors for the individual windows are one. Conditional on all visible slots under the reference law, every nonbridging tile product remains an independent fair sign, because a whole side is unseen. This holds jointly and independently of the bridging products. Adding at most two terms to a sum of at least $q-2$ fresh signs changes the expected sign from zero by at most $K/\sqrt q$, by the central binomial coefficient bound, increasing $K$ for $q\le3$. The integrated group likelihood thus costs $O(\epsilon a/\sqrt q)$ in logarithms. There is no bridge beyond $b+2e-2$. As $q^{-1/2}\lesssim_\beta 1/e^\beta$, choosing $\epsilon$ depending only on $H,\beta$ gives every required comparison, preserved by projection. For $b$ bounded in terms of $\beta$, use the single hidden lag of Theorem~\ref{t:edge} and \eqref{e:group} for the lower bound, and Theorem~\ref{t:extreme} above. For a fixed marginal the iid CLT and uniform integrability of the absolute normalized sums give $J_m\to 2Q/\pi$, proving the last assertion.
\end{proof}

For fair bits a constant subplateau ending at $b+w-1$ has height at most $aw^{-\beta}$. Maximizing its guarantee from Theorem~\ref{t:edge} gives only $a b^{-\min(\beta,1/2)}$. For $\beta=1/2$ this is $a/\sqrt b$ although the full bound permits order $a b^{-1/4}$. The use of signs of tile sums limits the effect of any two partially revealed tiles regardless of their magnitudes.

Here is why the raw product test from the plateau proof would need another argument. Work conditionally on a group, with unit fair signs in each slot, and $e=q$ odd tending to infinity. Reveal $u=\lfloor e/2\rfloor$ signs at the start of one source tile and $u$ at the end of its translate, all positive. The separation is $b+2e-2u$. The product of those two tile sums has conditional mean $u^2$ and variance $(e-u)^2+2u^2(e-u)$. The remaining products have total variance $(q-1)e^2$ when only these signs are revealed. By Chebyshev the expected sign of the raw sum tends to one, whereas the sign built from the $W_j$ has conditional expectation $O(1/\sqrt q)$. This rules out a uniform conditional estimate of the latter size for the raw test. The argument precedes projection over hidden group locations and selectors.

\subsection{Rare bits at the boundary}\label{s:rareedge}
The lower bound in Theorem~\ref{t:moving} can lose a factor when the law changes with $b$. We resolve this for binary data. We also allow arbitrary downward steps when the invisible range ends within the dilution length.

Take a Bernoulli marginal with $0<p\le 1/2$, $Q=p(1-p)$, and suppose $h(k)=a$ for $k\le b$, $0<a\le H$. Write
\[
 H_r=h(b+r-1),\qquad
 \mathcal U_W=\min_{0\le l\le W}
 \left\{a\sqrt{l/b}+p\sum_{r=l+1}^W H_r\right\}.
\]
The minimum uses integers, including zero. Let $\mathcal R_b$ denote any one of $\mathcal E_b/Q$ and the two numbers $\sup_{\mathcal I_b}\pm(v-Q)/Q$.

\begin{theorem}\label{t:sparseedge}
For $1\le W\le\min(b,1/p)$ we have $\mathcal R_b\gtrsim\mathcal U_W$. If $H_r=0$ for $r>W$, then $\mathcal R_b\asymp\mathcal U_W$. In particular, at a hard cutoff $R=b+w-1$ for \emph{all} $1\le w\le b$,
\[
 \mathcal R_b\asymp a\min\{\sqrt{w/b},pw\}.
\]
For the power law of Theorem~\ref{t:moving}, let $W=\min(b,\lfloor 1/p\rfloor)$. Uniformly in $p,b,a$, with constants also depending on $\beta$,
\begin{equation}\label{e:sparseedge}
 \mathcal R_b\asymp_\beta
 \begin{cases}
 a b^{-\beta/(2\beta+1)},&p\ge b^{-1/(2\beta+1)},\\
 \mathcal U_W,&p<b^{-1/(2\beta+1)}.
 \end{cases}
\end{equation}
\end{theorem}

\begin{proof}
We first prove the numerical identity up to absolute factors
\begin{equation}\label{e:dual}
 \mathcal U_W\asymp p\max\left\{\sum_{r=1}^W g_r:
       0\le g_r\le H_r,\quad bp^2\sum_{r=1}^W g_r^2\le a^2\right\}.
\end{equation}
Splitting at $l$ and using Cauchy--Schwarz proves one direction. If the full list fits, use $l=0$. Otherwise set $g_r=\min(H_r,\lambda)$ with $\lambda>0$ chosen by continuity to saturate the square constraint. Take $l$ to be the number of entries at the cap. Then
$\sqrt l\,\|g\|_2\le\|g\|_2^2/\lambda\le\sum g_r$.
This proves the other direction with factor two and supplies a decreasing feasible list.

\emph{Matching on shifted indices.}
Suppose $b\ge32$ and set $d=\lfloor b/8\rfloor$. Use the accepted groups of length $d$ from Theorem~\ref{t:edge} and the two independent slots and selector from Theorem~\ref{t:moving}. At logical index $i$ put the source slot at physical site $i$ followed by the target slot at physical site $i+b$. A slot is active if its half-distance is $1/2$, of probability $u=2p(1-p)$. Within each group match consecutive active slots precisely when they are a source at index $i$ followed by a target at index $j$. Here $j\ge i$, $r=j-i+1$ and the physical distance is $b+r-1$. Keep only $r\le W$ and set $g_r=0$ for $r>W$. On their independent fair signs use a single group factor
\[
 1\pm\epsilon a\,\psi\left(\frac{\lambda_0}{a}
             \sum_{\rm matches}g_r\,\sigma_i\tau_j\right),
 \qquad \psi(x)=\max(-1,\min(1,x)),
\]
where $\lambda_0\in(0,1/2]$ is a small absolute constant. The matched pairs are disjoint. Given proposals and all slot data except signs, their sign products are independent fair bits in sign notation. Hence the factor is normalized, preserves every single sign law, and integrates to one whenever no pair is fully visible. Indeed one can flip one hidden sign in every pair. This proves the iid $b$-law.

For $k\le b$ a bounded number of factors change in the independent completions, since their input spans are contained in $[z-d,z+d+b-1]$ for group start $z$ and starts are spaced by more than $d$. For $k>b$ a left internal pair requires $z\le-b$, a right one $z\ge k-d+1$. These factors stay on their own sides of the midpoint and do not reach the opposite window. A crossing requires $i\le0$ and $j\ge k-b>0$. The ordered list of active slots permits at most one such match, since consecutive matched intervals are disjoint. A group with a crossing has no internal pair. Given the visible signs every other product in that group remains independently fair. Omitting the crossing term therefore gives conditional mean zero for the test. By the Lipschitz bound the change of the factor from one is at most $\epsilon\lambda_0 g_r\le\epsilon\lambda_0 h(k)$. This proves all log bounds for sufficiently small $\epsilon=\epsilon_H$, by comparison before averaging the inputs. There is exact independence beyond the last allowed lag.

\emph{Gain after clipping.}
Reversing both signs of a match eliminates all correlations between distinct matches. Given a specified match, the other matches have both endpoints outside its interval in the ordered list. For any two such possible endpoints, conditional on the specified match and the group, the probability of both being active is still $u^2$. Thus, under the reference law conditional on this match, the rest $Z$ of the argument of $\psi$ has
\[
 \E Z^2\le \frac{\lambda_0^2}{a^2}\,d u^2\sum_{r\le W}g_r^2
 \le 4\lambda_0^2 .
\]
The mixed terms vanish by independent signs. Choose $\lambda_0$ so $P(|Z|\le1/2)\ge1/2$. For $x=\lambda_0g_r/a\le1/2$, averaging the matched product times the test gives the mean of $(\psi(Z+x)-\psi(Z-x))/2$. This is nonnegative everywhere and equals $x$ on $|Z|\le1/2$. Thus the desired signed correlation conditional on the match is at least $\epsilon\lambda_0 g_r/2$.

The probability of a specified match inside a group is $u^2(1-u)^{2r-2}\gtrsim p^2$ for $r\le W$, since $u\le1/2$ and $uW\le2$. For $r\le\lfloor d/2\rfloor$ there are at least $d/2$ placements. Midpoints contribute no covariance because each conditional sign mean stays zero and the auxiliary data retain their product law. The two half-distances and selection each cost a factor $1/4$ per pair. Multiplying by start density of order $1/d$ and dividing by $Q$ gives a gain of order at least
$p\sum_{r\le\min(W,\lfloor d/2\rfloor)}g_r$.
This retains a constant fraction of the full sum by monotonicity and $W\le b$. For $b<32$ the same lower bound follows by using only the first invisible lag in Theorem~\ref{t:edge}. In that formula one product already has first norm $(2Q)^2$ at $e=1$ and $W$ is bounded. The two signs give the minimax lower bound. This proves the claimed general lower estimate.

\emph{Upper estimates.}
For an invisible range of width at most $W$, take an optimizer $l$ in $\mathcal U_W$. If $l=0$ use all known covariances and bound the rest by $|\gamma_k|/Q\lesssim p h(k)$. For $1\le l\le b/2$ use \eqref{e:estimate} at width $l$. As in Theorem~\ref{t:moving}, the rectangular part costs $O_H(a\sqrt{l/b})$ in normalized units. The residual weights $1-p_l(j)$ lie in $[0,1]$ and vanish for $j<l$, so the same pair bound suffices. For $l>b/2$ returning $Q$ costs $O_H(a)$ by Theorem~\ref{thm:finite}. These estimators return $Q$ on the iid input. This proves the upper bound for each quantity.

For a plateau with $pw\le1$ the formula follows by concavity in $l$, taking $W=w$. For $pw>1$ the rectangular upper bound still works at $l=w$ when $w\le b/2$, and returning $Q$ suffices otherwise. In \eqref{e:edge}, $ep\ge1/7$, so a centered $e$-sum has fourth moment at most $3(eQ)^2+eQ=O((eQ)^2)$. The independent product sum therefore has first norm comparable to $eQ\sqrt q$ by interpolation. This proves the remaining plateau claim.

For the power law the first branch of \eqref{e:sparseedge} follows from $J_m\asymp Q$ when $mp\ge1$. In the second branch, if $W=b$ we are done. Otherwise $pW\ge1/2$ and $bp^2W^{1-2\beta}\lesssim_\beta1$ since $bp^{2\beta+1}\le1$. A constant feasible list $g_r=c_\beta a W^{-\beta}$ in \eqref{e:dual} gives $\mathcal U_W\gtrsim_\beta aW^{-\beta}$. Use the same optimizer as before. For $l\le b/2$ define $p_0(j)=0$ if needed and split the residual as
\[
 1-p_l(j)=(p_W(j)-p_l(j))+(1-p_W(j)).
\]
For $r=j+1\le W$ the first part costs the sum in $\mathcal U_W$ up to constants. Its remaining support through $2W$ costs $O_H(pa W^{1-\beta})$. The second part costs $O_{H,\beta}(aW^{-\beta})$ by doubling the tents from width $W$ as in Theorem~\ref{t:moving}. Both are absorbed. For $l>b/2$ the preceding constant estimator works again.
\end{proof}

For example, if $bp\le1$ the full list fits \eqref{e:dual}, so the power-law error in normalized units is comparable to $ap\sum_{r=1}^b r^{-\beta}$. At $\beta=1$ the accumulation over the hidden spacings gives a logarithm. These results still concern exact local distributions.

\section{Estimating a binary response from one interval}\label{s:risk}
Now observe one realization of $N$ consecutive bits from an infinite stationary process under \eqref{eq:qb}, $h\downarrow0$. Let $p=P(X_0=1)\in(0,1/2]$, $Q=p(1-p)$ and $\target=v/Q$. This is the long-run variance in units of the independent variance. Section~\ref{s:pressure} gives its interpretation as normalized susceptibility to a uniform field. There is no assumption of a particular Hamiltonian.

Let $M=\lceil1/p\rceil$ and for nonnegative integers $m$ put
\begin{equation}\label{e:T}
 T_m=\begin{cases}
 p\sum_{k=m+1}^M h(k)+h(M+1),&m<M,\\
 h(m+1),&m\ge M .
 \end{cases}
\end{equation}
For tolerance $0<\eta\le\infty$ put $r_0=0$ and
\begin{equation}\label{e:B}
 L_m=1+\log_+\frac{m}{N\eta^2},\qquad
 r_m=\sqrt{mL_m/N}\quad(m\ge1),\qquad
 B_\eta=\min_{0\le m\le N}(T_m+r_m).
\end{equation}
Use $\log_+ x=\max(0,\log x)$ and $L_m=1$ at $\eta=\infty$. Let $P_0=P_{0,p}$ be the independent law and $\mathcal P(p,h)$ the specified class. Use root loss $R_P(Y)=\|Y-\target(P)\|_{L^2(P)}$.

\begin{theorem}\label{t:risk}
Uniformly in $N,p,h,\eta$,
\begin{equation}\label{e:risk}
 \inf_{Y:\ R_{P_0}(Y)\le\eta}\ \sup_{P\in\mathcal P(p,h)} R_P(Y)
 \asymp B_\eta .
\end{equation}
Estimators in this infimum may use $p,h$. For each $0<\eta<\infty$ one estimator using only $N,H,\eta$ satisfies simultaneously
\begin{equation}\label{e:adaptive}
 \sup_{0<p\le1/2} R_{P_{0,p}}(Y)\le\eta,\qquad
 \sup_{P\in\mathcal P(p,h)}R_P(Y)\lesssim B_\eta+\eta
 \quad\text{for every }p,h .
\end{equation}
At $\eta=0$ the risk in \eqref{e:risk} has order $T_0$.
\end{theorem}

The two-width batch combination appears in Liu and Flegal \cite[(13)]{LF}. Chan and Yau \cite[Definition 4 and Theorem 3]{CY} address local asymptotic minimax rates for converging flat tops under different regularity and dependence assumptions. Casini and Perron \cite[Section 4.1 and Theorem 4.1]{CP} study kernel risk under autocovariance envelopes and cumulant controls. Mastrilli \cite[Theorem 4.1]{Mast} obtains a related lower bound for the structure factor of unit-intensity spatial point processes. Scale comparison with a logarithmic price occurs in Lepski and Spokoiny \cite[Section 2]{LS}. For risk constrained at one distribution see Brown and Low \cite[Theorem 1]{BL} and Duchi and Ruan \cite{DR}. Here the entire sample law is binary with a prescribed, possibly very small mean. The lower alternatives must realize the bias and an information bound subject to every cut, even across abrupt changes of the envelope.

\subsection{Bias and fluctuation}
Put $x_m=P_m/Q$, including $x_0=1$, and $D_l=v_l/Q-1$. From \eqref{e:pair} applied to uncentered bits, $|\gamma_k|\lesssim p^2 h(k)$. For $m<M$ compare the flat tops at $m$ and $M$. Their weights agree through lag $m$, and the lags above $M$ up to $2M$ cost $O_H(pM h(M+1))$ after normalization. Use \eqref{e:flat} at $M$ for the remainder, or directly at $m$ for $m\ge M$. Hence
\begin{equation}\label{e:bias}
 |x_m-\target|\lesssim T_m,\qquad
 |D_l|\lesssim\min(lp,1).
\end{equation}
The second inequality uses the pair estimate and Theorem~\ref{thm:finite}.

On a cell of length $l$ put $Z_i=X_i-p$ and
\[
 A_l(p)=\frac{1}{l}\left[\Big(\sum_i Z_i\Big)^2-\sum_i Z_i^2\right].
\]
Then $\E A_l(p)=QD_l$ and $\|A_l(p)\|_2\lesssim Q$. Here is a proof valid for any centered square-integrable score $Z$ of variance $Q$. For dyadic $l$ split the numerator recursively into the internal numerators and twice the product of adjacent half sums. Each product at width $d$ has second norm $O_H(dQ)$ by the upper cut and the variance comparison. Its centered sum over the $l/d$ disjoint cells at this level has second norm $O_H(\sqrt{l/d}\,dQ)$ by the same comparison on the cell grid. Sum this geometric series. The total mean is $V_l-lQ=O_H(lQ)$. For general $l$ split into decreasing binary pieces and append each to its prefix. Internal terms cost $O_H(lQ)$ altogether, and each additional product with a piece of length $d$ costs $O_H(\sqrt{ld}\,Q)$. This series has the same bound. Removing the sample diagonal has avoided a fourth-moment or inverse-occupation cost.

Average $A_l(p)$ over disjoint full cells in the sample, writing $\overline A_l(p)$ for the result. Its standard deviation divided by $Q$ is $O_H(\sqrt{l/N})$ by Theorem~\ref{thm:finite}. If $2m\le N$ use
\[
 1+\big(2\overline A_{2m}(p)-\overline A_m(p)\big)/Q.
\]
For $m=0$ or $2m>N$ use 1, since $\target$ is bounded and $\sqrt{m/N}$ is bounded below in the latter case. Minimizing gives the upper bound at $\eta=\infty$.

\subsection{Unknown occupation and envelope}\label{s:adapt}
We first construct a fixed-confidence estimate of $x_m$ on a chunk of size $t\ge2m$. For each $l=m,2m$ use its $t'=l\lfloor t/l\rfloor\ge t/2$ retained sites, their empirical mean $\bar X$ and the cell average $\overline A_l$. For any fixed $\delta>0$, choose $K=K(H,\delta)\ge1$ so that simultaneously for both lengths, except with probability at most $\delta$,
\begin{equation}\label{e:good}
 |\bar X-p|\le K\sqrt{p/t'},\qquad
 |\overline A_l(p)-Q D_l|\le KQ\sqrt{l/t'} .
\end{equation}
This follows by Chebyshev and the preceding estimates. For all data,
\[
 \overline A_l(\bar X)=\overline A_l(p)-(l-1)(\bar X-p)^2
\]
by expansion, since each index has $l-1$ partners.

If $t'\bar X<16K^2$ set the correction $\widehat D_l=0$. Otherwise set
\[
 p'=\min(\bar X,3/4),\qquad
 \widehat D_l=\overline A_l(\bar X)/(p'(1-p')) .
\]
On \eqref{e:good} the first case implies $t'p\le25K^2$, hence $|D_l|\lesssim K^2l/t'$. In the other case $t'p\ge4K^2$, $|\bar X-p|\le p/2$ and the denominator is comparable to $Q$. The denominator's relative error times $|D_l|$ is at most
\[
 K_{H,\delta}\min(lp,1)/\sqrt{t'p}\le K_{H,\delta}\sqrt{l/t'} .
\]
The quadratic centering cost after division by $Q$ is $O_{H,\delta}(l/t')$. Thus $1+2\widehat D_{2m}-\widehat D_m$ estimates $x_m$ within $K_{H,\delta}\sqrt{m/t}$ except with probability $\delta$.

Use scales $\mathcal G=\{0,1,2,4,\ldots\}\cap[0,N]$. For $m>0$ take $k_m=\lceil A L_m\rceil$ consecutive disjoint chunks of length $\lfloor N/k_m\rfloor$, ignoring the remainder. If that length is less than $2m$, set $Y_m=1$. Otherwise take the median of their estimates. Clip all estimates to a fixed bounded interval depending only on $H$ containing $1,\target$ and every $x_m$, available from Theorem~\ref{thm:finite}. Set $Y_0=1$.

Choose $\delta$ first with $2(e^H\delta)^{1/2}\le e^{-2}$. For $A\ge2$ there is $K_H\ge1$ independent of $A$ such that
\begin{equation}\label{e:median}
 \Prob\{|Y_m-x_m|>u_m\}\le e^{-2A L_m},\qquad
 u_m=K_H\sqrt{A+1}\,r_m,\qquad u_0=0.
\end{equation}
Indeed any specified $j$ bad chunks have probability at most $(e^H\delta)^j$ by successive upper cuts. Sum over at most $2^{k_m}$ subsets of at least half the chunks. In the usable case the chunk length is at least $N/(2k_m)$. In the deterministic case $N<2mk_m$, so $(A+1)r_m^2>1/2$ and the tolerance covers the whole error.

Take the smallest $m\in\mathcal G$ such that
\[
 |Y_m-Y_l|\le4u_l\quad\text{for every }l\in\mathcal G,\ l>m,
\]
and output $Y=Y_m$. To check the entire interval of scales let $j$ minimize $T_j+r_j$ on $\mathcal G$. This costs at most $O_H(B_\eta)$ by rounding a positive optimum up, since $r_{2m}\le2r_m$. If it exceeds the last dyadic, $B_\eta\ge1/\sqrt2$ and the anchor suffices for the comparison. Let $d_0=K'_H T_j$ bound all biases from $j$ on by \eqref{e:bias}. The comparisons use \emph{every} larger dyadic scale, including the last one whether or not it yields usable chunks. No independence across scales will be needed. Let $F$ be the largest $u_l$ among failures in \eqref{e:median}, or zero if there are none. We claim
\begin{equation}\label{e:det}
 |Y-\target|\lesssim u_j+d_0+F .
\end{equation}
Choose the first positive $k\ge j$ in the grid with $u_k\ge d_0$ and $u_k>F$. Every scale from $k$ on succeeds, so $k$ passes the selection comparisons by the triangle inequality. The selected estimate lies within $4u_k$ of it. If $k=j$ this suffices. Otherwise the preceding positive tolerance, if available from $j$ on, is at most $\max(d_0,F)$, and consecutive positive tolerances have ratio at most two. If $j=0$ and $k=1$, then $F=0$, $d_0\le u_1$, and zero itself passes all comparisons. If no $k$ exists the last tolerance is at least $1/\sqrt2$ and either $F$ reaches it or $d_0$ exceeds it. Clipping gives \eqref{e:det} also in this case.

By \eqref{e:median},
\[
 \E F^2\le K_H^2(A+1)\sum_{m\in\mathcal G,\ m>0}\frac mN L_m e^{-2A L_m}
 \le K'_H(A+1)e^{-2A}\eta^2 .
\]
Below $N\eta^2$ sum the dyadic lengths. Above it the normalized summands after removing $e^{-2A}\eta^2$ are $z^{1-2A}(1+\log z)$ at doubling values $z=m/(N\eta^2)>1$, uniformly summable for $A\ge2$. At independence use $j=0,d_0=0$ in the deterministic argument regardless of the nominal envelope. Fixing $A$ sufficiently large in terms of $H$ gives the exact iid budget. Equation~\eqref{e:det} now proves \eqref{e:adaptive}. For known inputs use the ordinary estimator if its proved upper bound $C_H B_\infty\le\eta$. Otherwise $\eta<C_HB_\eta$, so \eqref{e:adaptive} gives the upper half of \eqref{e:risk}.

\begin{remark}[Explicit tuning]\label{r:tuning}
One conservative implementation takes $C=e^H$, $U=U(C)$ and
\[
 \delta=e^{-4}/(4C),\qquad K=100U^2\sqrt{C/\delta},\qquad K_H=1000UK^2
\]
in \eqref{e:good} and \eqref{e:median}. Clip to $[-3U,3U]$, choose the least integer $A\ge2$ with $400K_H^2(A+1)e^{-2A}\le1$, and use the lower median in a tie. All the constants below may be chosen before seeing $p,h$ or the data.

Here are bounds verifying the constants. A doubled half-product at width $d$ has second norm at most $\sqrt C\,U dQ$. The geometric sum over dyadic levels for the centered numerator costs at most $4\sqrt C\,U^{3/2} lQ$. In a binary decomposition of $l$, joining the pieces to their prefixes adds at most $2\sqrt C\,U Q\sum_d\sqrt{ld}\le7\sqrt C\,U lQ$. The full mean costs at most $UlQ$. Thus $\|A_l(p)\|_2\le12\sqrt C\,U^{3/2}Q$. Chebyshev on each average and each mean gives total failure at most $2(144CU^4+U)/K^2\le\delta$. We have $|D_l|\le\min(2Clp,U)$, $C\le U$, and the nonzero branch on \eqref{e:good} has $p'(1-p')\ge Q/8$. Its three errors after division are bounded by $8K\sqrt{l/t'}$, $16K^2l/t'$ and $32KU\sqrt{l/t'}$ respectively, using $|p'(1-p')-Q|\le|p'-p|$. The zero branch costs at most $50CK^2 l/t'$. Thus each correction costs at most $60UK^2\sqrt{l/t'}$, and both combined cost at most $360UK^2\sqrt{m/t}$. The chunk length bound gives the stated $K_H$, also sufficient for the deterministic branch. At iid, if $F=0$ the anchor passes. Otherwise the next successful tolerance above $F$ is at most $2F$ if it exists, giving $|Y-1|\le10F$. If it does not exist, clipping gives the same inequality since $F\ge K_H/\sqrt2$. The dyadic sum for $\E F^2$ costs at most $4K_H^2(A+1)e^{-2A}\eta^2$, using $z^{1-2A}(1+\log z)\le z^{-2}$ above one. This verifies the choice of $A$.
\end{remark}

\subsection{Binary alternatives and the lower bound}\label{s:alt}
Scale $h$ down by $1/(4\max(1,H))$ and retain its name. This restricts the class and reduces $B_\eta$ by at most a factor depending only on $H$. If $T_0=0$ there is nothing to prove. Let $m_*$ be the first positive integer with $T_{m_*}\le r_{m_*}$. It exists since $T_N\le(2+p)/4<1\le r_N$. Write $B=B_\eta$, $b=\lfloor m_*/4\rfloor$. Then
\begin{equation}\label{e:cross}
 B\le2r_{m_*},\qquad T_b\gtrsim B.
\end{equation}
For $b>0$, use $T_b>r_b$, $m_*/b\le7$ and $L_{m_*}\le L_b+\log 7$. For $b=0$ use $B\le T_0$. This allows a benchmark much smaller than the first positive noise level.

We construct a number $D_0\gtrsim T_b$ and finitely dependent laws $P_\tau$ satisfying every cut, for $0<\tau\le\tau_0$ with $\tau_0$ an absolute small constant, such that
\begin{equation}\label{e:KL}
 \target(P_\tau)-1\gtrsim\tau D_0,\qquad
 \KL(P_\tau^{[N]}\Vert P_0^{[N]})\lesssim N\tau^2 D_0^2/m_* .
\end{equation}
Here $\KL$ is relative entropy with natural logarithms. We may retain common auxiliary variables for its upper bound, then project by Jensen. The cost of a density $1+z$ of mean one is at most $\E z^2$ under the reference law, by $\log(1+z)\le z$.

\emph{Below the dilution length, $b<M$.} Put
\[
 g_d=\ind_{\{d\le M\}}\min(h(d),h(b+1)),\qquad
 G=\sum_{d\ge1} g_d,\qquad D_0=pG .
\]
This dominates the sum in $T_b$ and also $h(M+1)$ since $pM\ge1$, hence $D_0\ge T_b/2$. Activate sites independently with probability $q=3p/2\le3/4$. Give active sites independent fair labels left and right. Pair consecutive active sites if labeled left then right. Output zero on inactive sites and use independent Bernoulli $2/3$ reference bits on active sites. On each pair of spacing $d$ tilt by
\[
 1+\tau g_d (x-2/3)(y-2/3).
\]
The pairs are disjoint. Each conditional marginal is unchanged and the unconditional mean is $p$. Singly observed pairs integrate out. All internal pairs of a window are determined by its own flags and labels. Across two windows there is at most one additional pair, from the last left active to the first right active if the gap permits it. Removing its factor leaves exactly the product of the separate conditional likelihoods, whose internal inputs are independent. Thus after integration the ratio is within $\tau g_k$ of one, and its log is bounded by $2\tau g_k\le h(k)$.

The pairing probability at distance $d$ is $q^2(1-q)^{d-1}/4$ and the active variance is $2/9$. Conditional means depend only on independent flags. Therefore
\[
 \gamma_d=\tau p^2(1-q)^{d-1}g_d/36,\qquad
 \KL(P_\tau^{[N]}\Vert P_0^{[N]})\le N\tau^2p^2\sum_d g_d^2/36 .
\]
For the entropy retain the flags and labels in the sample and add the costs of fully observed pairs only. For $d\le M$ the void probability is at least $e^{-6}$ since $\log(1-q)\ge-q/(1-q)$ and $M-1<1/p$. Thus $2\sum\gamma_d/Q\gtrsim\tau D_0$. The first $b+1$ weights equal their maximum, giving $\sum g_d^2\le G^2/(b+1)$, with $m_*<4(b+1)$. This proves \eqref{e:KL}. Compare the renewal construction of binary correlations with the Kaluza condition in Zamparo \cite[Theorem 3.2]{Zam}. Our matching accommodates sudden drops and controls both the window likelihood and the entropy. Allowing either sign and using $g_d=h(d)\ind_{\{d\le\min(M,n-1)\}}$ also proves the lower estimates of \eqref{e:binary} directly. The first half of the lags carries at least half the mass up to rounding and has triangular weight bounded below.

\emph{At or above the dilution length, $b\ge M$.} Put $R=b+1$, $D_0=h(R)=T_b$. If $R\ge16$, use accepted blocks of length $2s$, $s=\lfloor R/8\rfloor$, from Section~\ref{s:local}. On the iid bits tilt by $1+\tau h(R)f_1 f_2$, using on either half
\[
 f=(\sgn T-\E\sgn T)/2,\qquad T=\sum_{i=1}^s(X_i-p).
\]
Since $8s\le R$, the cut cost is at most $K\tau h(R)$ through $R$ and zero later. The total covariance across a block is $\tau h(R)(\E|T|)^2/4$ with equal entries by exchangeability. As $sp\ge1/16$, the binary formula for $J_s$ gives $(\E|T|)^2\gtrsim sp$. Start density is comparable to $1/s$. The cost of all blocks meeting the sample is $O((1+N/R)\tau^2 h(R)^2)$, even revealing unobserved parts of intersected blocks and the starts. This proves \eqref{e:KL} since $R\asymp m_*\le N$ up to constants. For $R<16$, $p$ is bounded below and $m_*$ bounded. Use the adjacent matching of Section~\ref{s:local} with the same centered sign on a singleton and coefficient $\tau h(R)$. Its covariance per pair is $\tau h(R)Q^2$ and its entropy cost is at most $\tau^2 h(R)^2$. This covers all scales.

Choose $\tau=cB/D_0$ with $c$ sufficiently small by \eqref{e:cross}. The separation is at least $c'B$ with $c'\gtrsim c$, and
\begin{equation}\label{e:entropy}
 \KL(P_\tau^{[N]}\Vert P_0^{[N]})
 \lesssim c^2 NB^2/m_*
 \lesssim c^2(1+\log_+(B/\eta)).
\end{equation}
Indeed if $NB^2/m_*>1$ then $m_*/N<B^2$ and we can substitute in $L_{m_*}$ using $B\le2r_{m_*}$. Otherwise the claim is immediate. At $\eta=\infty$ take $c$ small enough for entropy at most $1/8$. Pinsker's inequality bounds total variation by $1/4$. Testing by whichever parameter is closer to the estimate gives a sum of error probabilities at least $3/4$, and an error in this test costs at least half the separation. This proves the ordinary lower bound.

For finite tolerance consider $E=\{|Y-1|\ge c'B/2\}$. Then $P_0(E)\le4\eta^2/(c'B)^2$. Projection to this event bounds the entropy below by $P_\tau(E)\log(1/P_0(E))-\log2$. Choose $c$ small first and then $B/\eta$ sufficiently large. Equation~\eqref{e:entropy} forces $P_\tau(E)\le1/2$, giving root error of order at least $B$. For bounded $B/\eta$, at an ordinary minimizer $m/N\le B_\infty^2\le B^2$, so its extra logarithm is bounded and $B\lesssim B_\infty$. This proves \eqref{e:risk}. Finally the iid law charges every word, so zero tolerance forces 1. The bias bound at zero and the first matching construction with $b=0$ give order $T_0$. This also rules out exact multiplicative adaptation including $h=0$, since that envelope forces zero risk while fixed nonzero finite cutoffs admit vanishing risk as $N$ increases.\hfill$\square$

\begin{remark}[Effective observation length for known inputs]\label{r:eff}
There is also a reduction of the constrained problem to the ordinary one. It clarifies which part needs adaptation. For $B=B_\eta>0$, $0<\eta<\infty$, write $\lambda=1+2\log_+(B/\eta)$ and $s_m=\sqrt{m/N}$. Then
\[
 B\le\min_{0\le m\le N}(T_m+s_m\sqrt\lambda)\le (1+e^{-1/2})B .
\]
Indeed $r_m\le s_m\sqrt\lambda$ for $s_m\le B$, and the larger $s_m$ are already too costly. At an optimizer for $B$ with $m>0$,
$s_m\sqrt\lambda\le r_m+s_m\sqrt{2\log(B/s_m)}\le r_m+B/\sqrt e$.
The zero index contributes no extra term.

For a direct upper proof use that optimizer and $k=\lceil A\lambda\rceil$ chunks for fixed large $A$. Use 1 at $m=0$, or if $km>N/2$, when the optimizer inequality gives $B\gtrsim1/\sqrt{A+1}$. Otherwise on each chunk of length $\lfloor N/k\rfloor$ use the ordinary estimate at $m$, of root error $O_H(\sqrt{A+1}\,B)$. For its median $Y'$ and $K=K'_H\sqrt{A+1}$, Chebyshev, the adjacent upper cut and a union bound over failing half-sets give
$\Prob(|Y'-\target|>uKB)\le(e^{-2}/u)^k$ for $u\ge1$, on taking $K'_H$ sufficiently large. Output 1 when $|Y'-1|\le KB$ and $Y'$ otherwise. Integrating the bound gives worst root error $O_H(KB)$ and iid squared error at most $(1+2/(k-2))K^2 B^2e^{-2k}\le\eta^2$ for sufficiently large $A$.

For the reverse reduction take $k=\lceil c\lambda\rceil$ with $0<c<1$ small and $s=\lceil N/k\rceil$. Use the ordinary alternative proved above at length $s$. For $k\le N$, $\sqrt{m/s}\ge s_m\sqrt{c\lambda/2}$ for $m\le s$, so the display bounds its separation below by a constant times $\sqrt c B$. For $k>N$, the ordinary benchmark at one is at least $\min(T_0,1)\gtrsim_H B$. Partition $N$ into at most $k$ consecutive pieces of length at most $s$. The marginal entropies relative to iid are bounded by a common constant by projection. The joint density relative to their product is at most $e^{(k-1)H}$. Adding the log ratios bounds full entropy by $C_H k$, independently of $c$. The preceding event argument applies for $B/\eta$ large, choosing $c$ small first. For bounded ratio the ordinary benchmark at $N$ already suffices. This reduction uses actual alternatives of bounded information and requires the inputs to set $B$. It does not produce the simultaneous procedure \eqref{e:adaptive}.
\end{remark}

\subsection{Consequences for observation length}
At fixed $p$ and $h(k)=c k^{-\beta}$ with $0<c\le H$, $\beta>0$, the ordinary root rate is $N^{-\beta/(1+2\beta)}$. For $\eta=N^{-a}$, $a>\beta/(1+2\beta)$, the constrained and adaptive orders are $(\log N/N)^{\beta/(1+2\beta)}$. Indeed $T_m\asymp m^{-\beta}$ beyond the fixed $M$, and at $m$ of order $N^{1/(1+2\beta)}$ or $(N/\log N)^{1/(1+2\beta)}$, respectively, the two terms balance. Smaller scales pay at least the bias there and larger ones pay at least the noise. In contrast Theorem~\ref{t:oracle} gives exact-law error of order $N^{-\beta}$, since $J_r\asymp Q$ eventually and the retained amplitudes sum to order $h(N)$ at any fixed multiple of $N$. For fixed $p$ and $h(k)=c/(\log(e+k))^\beta$ both ordinary root risk and normalized exact-law error have order $(\log N)^{-\beta}$ as $N\to\infty$. Indeed the exact-law lower bound applies also to one sample, since its distribution is identical for the two alternatives, and $m=\lfloor\sqrt N\rfloor$ suffices in the ordinary upper bound. With $h(k)=c/k$, $p\downarrow0$ and $N\le p^{-2}$, $B_\infty\asymp_c p\log(1/p)$. Scales $m\le\sqrt M$ leave at least a fixed fraction of the logarithm, larger scales already pay $\sqrt{m/N}\ge p M^{1/4}$, and $m=0$ suffices above.

For the cutoff comparison in the introduction take $N=b\ge4$, $p=1/2$ and $h(k)=a\ind_{\{k<N\}}$, $a\le\min(1,H)$. The exact law gives every possibly nonzero covariance. Yet $T_0=2a$, $T_m\ge a$ for $m<N-1$, and larger scales pay at least $\sqrt{(N-1)/N}$. Thus $B_\infty\asymp a$.

\section{Endpoint and path convergence for a specified array}\label{s:array}
Use right-continuous step paths on $[0,1]$, with the Skorokhod $J_1$ topology throughout. Row length $n$ may run through any sequence tending to infinity. Our macroscopic mixing condition is
\begin{equation}\label{e:macro}
 \alpha_n(\lceil\varepsilon n\rceil)\longrightarrow0
 \quad\text{for every fixed }\varepsilon>0 .
\end{equation}
Even with common adjacent comparison this need not be relative mixing at the same separations. For example mix an all-zero row and iid Bernoulli $n^{-2}$ letters equally, $n\ge2$. This law differs from the zero row by $O(1/n)$ in total variation. Two specified hits have joint-to-product ratio two at every distance. For a window the iid probability of all zeros is at least $(1-n^{-2})^n\ge1/2$. The mixture density against the iid law thus lies between $1/2$ and $3/2$ on every word, giving a common adjacent comparison.

\subsection{A path criterion also valid without stationarity}
For increments including any deterministic centering write $S_n(t)$ for the sum through $\lfloor nt\rfloor$ and $S_n(I)=S_n(t)-S_n(s)$ for $I=(s,t]$. Put
\[
 \omega_n(\delta,x)=\sup_{|I|\le\delta}P\{\|S_n(I)\|>x\}.
\]
We use the following direct consequence of the stopping-time criterion of Aldous \cite[(4.2), Theorem 4.4(ii)]{Aldous}.

\begin{lemma}\label{l:aldous}
For finite-dimensional step sums with a common \emph{upper} adjacent comparison $C$, tightness at each deterministic time and
\begin{equation}\label{e:short}
 \lim_{\delta\downarrow0}\limsup_n\omega_n(\delta,x)=0\qquad(x>0)
\end{equation}
give $J_1$ tightness. Every limit has no fixed discontinuities. Under \eqref{e:macro} it has independent increments, and under stationarity of the row increments it also has stationary increments.
\end{lemma}
\begin{proof}
Extend constantly after time one. For a bounded stopping time $\tau$ of the natural step filtration and deterministic $u\ge0$, partition by $i=\lfloor n(\tau\wedge1)\rfloor$ and $j=\lfloor n((\tau+u)\wedge1)\rfloor$. For $i<n$ the event fixing these two indices is measurable by step $i$. It restricts $\tau$ to a deterministic portion of the step, where the filtration is constant, and strict endpoints can be tested by countable limits. For $j>i$ the upper cut bounds the probability of this event and an increment exceeding $x$ by $C$ times its probability times $\omega_n(u+1/n,x)$. Sum and let $u=u_n\downarrow0$ to apply Aldous's criterion. Equivalently for vectors apply the scalar stopping-time bound to the norm of the increment in the metric-space criterion. In fact the same first-crossing split gives compact containment. Take a fixed fine mesh with $C\omega_n(2\delta,1)<1/2$ eventually. After a first exit from a large ball within a mesh interval the remaining change to its end has norm at most one with conditional probability at least half. Tightness at finitely many endpoints suffices.

Along a convergent subsequence, use \eqref{e:short} on pairs of continuity times of the limit approaching each deterministic time from both sides. Such times are dense because a c\`adl\`ag process has at most countably many fixed discontinuities of positive probability. Endpoint evaluation at 1 is continuous in $J_1$ as well. This excludes fixed jumps. Under \eqref{e:macro}, a diagonal choice gives $g_n=o(n)$ omitted sites with $\alpha_n(g_n+1)\to0$. Delete these sites at the boundaries of finitely many disjoint increment intervals. The cost tends to zero in probability by \eqref{e:short}. Factor the joint characteristic functions across the gaps, using that bounded complex tests of modulus at most one have covariance bounded in modulus by $16\alpha_n(g_n+1)$ by integration of indicators. This gives independence. Stationarity transfers in the same way, rounding discrepancies being negligible by \eqref{e:short}.
\end{proof}

\begin{proposition}\label{p:nonstat}
For real, possibly nonstationary rows satisfying the upper comparison and \eqref{e:macro}, let $Z$ be a stochastically continuous c\`adl\`ag process starting at zero with independent increments. Convergence to $Z$ is equivalent to \eqref{e:short} and, for every dyadic interval $I$ including $(0,1]$ and every $K<\infty$,
\[
 \lim_{r\to\infty}\limsup_n\sup_{|u|\le K}
 \left|\prod_{J\subset I,\ |J|=2^{-r}}\E e^{iu S_n(J)}
                  -\E e^{iu Z(I)}\right|=0 ,
\]
where $J$ ranges over the dyadic partition.
\end{proposition}
\begin{proof}
For fixed mesh the gap deletion in Lemma~\ref{l:aldous} replaces the product by the actual increment characteristic function up to $o(1)$ uniformly on compact frequency sets. Indeed a discarded sum $D$ costs at most $\E\min(2,K|D|)$. Thus the iterated test gives convergence of the dyadic increment laws. Factoring at different frequencies gives joint convergence on each dyadic partition. Approximation by dyadic times using \eqref{e:short} yields tightness at each fixed time. Lemma~\ref{l:aldous} and the dyadic laws identify the limit. Conversely, under path convergence, moving deterministic endpoints tending to a common time give vanishing increments by the absence of fixed jumps. Compactness gives \eqref{e:short}, and the same factorization proves the test.
\end{proof}
In fact the fine products may simply be replaced by the single increment laws on dyadic intervals. The proof gives this equivalence already at any fixed refinement. Compare the associated independent arrays for interval functions in Leadbetter \cite[Section 2, Theorem 2.1]{Lead}. This is a blocking and stopping-time consequence. It still uses laws of growing blocks and gives no extension of the sharp marginal bound of Theorem~\ref{t:extreme} to unequal site laws.

\subsection{Recovering activity from endpoint tightness}
Take stationary real rows $Y_{n,i}$ with $Y=Y_{n,1}\to0$ in probability and both adjacent bounds with a common factor $C=e^H$. Scaling is included in $Y$. Fix bounded continuous $\chi$ equal to the identity on $[-1,1]$ and zero outside $[-2,2]$. For a deterministic total center $b_n$, put
\begin{align*}
 S_n(t)&=\sum_{i=1}^{\lfloor nt\rfloor}Y_{n,i}-\frac{\lfloor nt\rfloor}{n}b_n,
 &X&=\chi(Y),\\
 \nu_n&=n\mathcal L(Y)|_{\R\setminus\{0\}},&
 d_n&=n\E X-b_n,\qquad
 W_n=\Var\sum_{i=1}^n\chi(Y_{n,i}).
\end{align*}

\begin{lemma}\label{l:activity}
If $S_n(1)$ is tight, with no decay assumption on gaps, then
\begin{equation}\label{e:act}
 \lim_{R\to\infty}\limsup_n nP(|Y|>R)=0,\quad
 nP(|Y|>x)=O_x(1)\ (x>0),\quad
 n\Var X+|d_n|=O(1).
\end{equation}
For symmetric one-site laws in particular $n\E(1\wedge Y^2)=O(1)$.
\end{lemma}
\begin{proof}
First, for centered letters $B_i$ bounded by $b$ in absolute value and of variance $q$,
\begin{equation}\label{e:four}
 \E\max_{j\le n}\left|\sum_{i\le j} B_i\right|^4
 \lesssim (nq)^2+b^2nq .
\end{equation}
For $q>0$ use successive first absolute crossings of $w=\max(b,A_H\sqrt{nq})$ from the last stopped value. The first crossing has probability at most $K_H nq/w^2$ by Theorem~\ref{thm:finite}. Each further one has conditional probability at most $1/2$ for large enough $A_H$, by the upper cut summed over deterministic stopping prefixes. Each overshoot is at most $w$. Below $2w$ bound the fourth power by $4w^2$ times the square. Above $2w$ sum the geometric crossing bound at multiples of $2w$. This gives \eqref{e:four} and the case $q=0$ is immediate.

Subtract an independent copy of the row. The difference row has symmetric word laws and factor $C^2$. At the first absolute crossing of level $x$, the suffix sum has the favorable sign with conditional probability at least $1/(2C^2)$ by lower comparison. Tight endpoints thus imply tight maxima, hence tight largest individual differences. The number of absolute letter differences above $x$ has mean $m$ and second moment at most $m+C^2m^2$. The chance of a positive count is at least $m/(1+C^2m)$ for $m>0$. Thus $m$ vanishes in the iterated large-threshold limit. Use
$P(|Y|>2x)P(|Y'|\le x)\le P(|Y-Y'|>x)$ and infinitesimality to get the first assertion.

For fixed $R>2$ put $Y^R=Y\ind_{\{|Y|\le R\}}$. If $n\Var Y^R$ diverged on a subsequence, the symmetrized truncated sum would have second moment at least $c_H n\Var Y^R$ and fourth moment at most $K_H(n\Var Y^R)^2$ eventually by Theorem~\ref{thm:finite} and \eqref{e:four}. Paley--Zygmund would force escape beyond every fixed bound with probability at least $\delta_H>0$ independent of $R$. Choose $R$ \emph{first} so the probability of any replacement in either row is eventually below $\delta_H/2$. This contradicts tightness, so $n\Var Y^R$ is bounded at that $R$. Since $\E Y^R\to0$, this controls the intensity on every fixed annulus inside $R$, and the first assertion handles larger values. The difference $X-Y^R$ is bounded and supported on $|Y|>1$, giving $n\Var X=O(1)$. The centered $X$ sum is tight by Theorem~\ref{thm:finite}, and the remainder sum is tight by the counts and largest sizes. Hence $d_n$ is bounded. In the symmetric case $Y^R$ has mean zero and the cap assertion follows directly.
\end{proof}

\subsection{The three characteristics}
\begin{theorem}\label{t:triplet}
Under the assumptions of Lemma~\ref{l:activity} on the rows and \eqref{e:macro}, convergence in law at time one is equivalent to $J_1$ convergence to a L\'evy process. For a prescribed triplet $(d,\sigma^2,\nu)$, with exponent
\[
 iud-\tfrac12\sigma^2u^2+\int(e^{iux}-1-iu\chi(x))\,\nu(dx),
\]
the necessary and sufficient tests are
\begin{equation}\label{e:trip}
 d_n\to d,\qquad \nu_n\to\nu\ \text{off zero},\qquad
 W_n\to\sigma^2+\int\chi^2\,d\nu .
\end{equation}
Off-zero convergence tests bounded continuous functions vanishing on a neighborhood of zero and includes tightness at infinity. Given convergence on either the dependent or iid side, agreement at the same centers is equivalent to
\begin{equation}\label{e:cal}
 W_n-n\Var X\to0 .
\end{equation}
If \eqref{eq:qb} holds with $h_n(m_n+1)\to0$, $1\le m_n=o(n)$, the last test in \eqref{e:trip} may use $nP_{m_n,n}$ or $nP_{m_n}$ computed for $X$ on the row.
\end{theorem}
\begin{proof}
Tight endpoints imply \eqref{e:act}. Conversely the three tests give \eqref{e:act} by the lower variance comparison. Under \eqref{e:act} take subsequences along which $d_n,W_n$ converge and $\nu_n$ has a vague limit off zero. Such extraction is possible by the annular bounds and Theorem~\ref{thm:finite}. No mass escapes to infinity. On compact annuli within $0<|x|\le1$, replacing $x^2$ by $(\chi(x)-\E X)^2$ costs $o(1)$ in the integrals since $\E X\to0$. Exhausting the open punctured unit interval with continuous cutoffs gives $\int(1\wedge x^2)\nu(dx)<\infty$.

Consider jointly the step sums of the two coordinates
\[
 (\chi(Y_{n,i})-\E X,\ Y_{n,i}-\chi(Y_{n,i})).
\]
For the moment clip the second coordinate at $\pm R$. On an interval of $l$ sites the squared norm of the sum has expectation $O_R(l/n)$. This follows from the upper variance bound and \eqref{e:act} since the second coordinate has mean and second moment $O_R(1/n)$. The chance of any clipping tends to zero as $R\to\infty$ uniformly in the limit by \eqref{e:act}. Hence the original joint process has tight fixed times and satisfies \eqref{e:short}. Lemma~\ref{l:aldous} gives tightness and every limit is a stochastically continuous process with stationary independent increments starting at zero, hence a L\'evy process.

We detail the identification, using the standard L\'evy--It\^o decomposition and uniqueness of the L\'evy--Khintchine triplet \cite[Theorems 8.1 and 19.2]{Sato}. Write $G(x)=(\chi(x),x-\chi(x))$. For a continuous test $f$ of compact support away from the origin in $\R^2$, the sum of $f$ over jumps is continuous under joint $J_1$ convergence. Indeed after the time changes giving uniform convergence, jump vectors at corresponding times differ by at most twice the uniform error and only finitely many limiting jumps exceed any fixed threshold. The array jump vectors are $G(Y_{n,i})-(\E X,0)$. Only letters outside a fixed neighborhood of zero can contribute eventually. Their counts have uniformly bounded second moments by \eqref{e:act} and the upper cut applied to pairs. Thus expectations converge, and uniform continuity removes the centering displacement at cost $o(1)$. The limiting expected sum is $\int f(G(x))\,\nu(dx)$. This identifies the joint L\'evy measure as $G_*\nu$ off zero.

The second coordinate is exactly a finite sum of its jumps. To see this pathwise in the limit, take a realization of subsequential $J_1$ convergence by the Skorokhod representation theorem. Every nonzero second component of an array jump has joint norm at least $(1-|\E X|)/\sqrt2$ since $|Y|>1$. After the time changes all these jumps must occur among the finitely many limiting joint jumps larger than, say, $1/3$ for all sufficiently large indices. Their vectors converge there. This leaves no continuous remainder in that coordinate. The first coordinate at time one has mean zero and variance $\lim W_n$ by \eqref{e:four} and uniform integrability. Its Brownian variance is therefore $\lim W_n-\int\chi^2\,d\nu$. Adding the coordinates compensates the jumps by $\chi(x)$, since the first component uses centered jumps and the second uses uncompensated jumps. Adding the drift $\lfloor nt\rfloor d_n/n$ gives precisely the displayed exponent, with $d=\lim d_n$.

This identifies every extracted limit under the tests. Starting with endpoint convergence, uniqueness of the triplet of that endpoint forces the same three characteristic limits on every subsequence. Endpoint evaluation gives the reverse path implication. Applying the theorem to iid rows changes only $W_n$, proving \eqref{e:cal}. If both laws converge, the Gaussian variances may differ with either sign. If the variance oscillates, convergence itself can fail.

Finally for $m=m_n$, direct subtraction in \eqref{e:P} and \eqref{e:grid} give
\[
 |W_n-nP_{m,n}|+|W_n-nP_m|
 \lesssim (h_n(m+1)+m/n)n\Var X .
\]
Here $P_m=2v_{2m}-v_m$ needs only the row. The lower bound $W_n\ge L(C)n\Var X$ shows that boundedness of either proposed replacement already forces $n\Var X=O(1)$ eventually, by absorption. Thus the error tends to zero in both directions.
\end{proof}

\subsection{How much of the Gaussian variance can change?}
\begin{corollary}\label{c:gaussian}
Assume the hypotheses of Theorem~\ref{t:triplet} and endpoint convergence on the dependent side, with Gaussian variance $\sigma^2$. For each cluster value $q$ of $n\Var X$, put $q_0=q-\int\chi^2\,d\nu$. Then
\begin{equation}\label{e:ginterval}
 q_0\ge0,\qquad C^{-5}q_0\le\sigma^2\le C^5q_0 .
\end{equation}
The iid endpoints along that subsequence have Gaussian variance $q_0$. In particular a limit with zero Gaussian variance forces agreement, in either direction. For any fixed stationary source with adjacent factor $C$ and square-integrable site score of variance $Q$, its variance rate satisfies $C^{-5}Q\le v\le C^5Q$.
\end{corollary}
\begin{proof}
Work along the subsequence giving $q$. By the independent tests, or the annulus argument in Theorem~\ref{t:triplet}, $q_0\ge0$ and is the iid Gaussian variance. For $0<\rho<1$ with $\nu\{|x|=\rho\}=0$, let $B_{n,i}$ be $Y_{n,i}\ind_{\{|Y_{n,i}|\le\rho\}}$ centered at its expectation. Removing the centered jumps of the first coordinate with $|Y_{n,i}|>\rho$ from the joint limit proof gives
\[
 n\Var B_{n,1}\longrightarrow q-\int_{|x|>\rho}\chi^2\,d\nu,\qquad
 \Var\sum_{i=1}^n B_{n,i}\longrightarrow
 \sigma^2+\int_{0<|x|\le\rho}\chi^2\,d\nu .
\]
For the first formula the squared-mean correction changes by $o(1)$ after multiplication by $n$, since the removed mean is $O_\rho(1/n)$ and $\E X\to0$. For the second, the jump test on the limiting vector $(z_1,z_2)$ is $z_1\ind_{\{|z_1+z_2|>\rho\}}$. The small centering displacement changes no limiting classification, by jump matching and the null boundary. The deterministic compensations converge by off-zero convergence. This leaves the Brownian component plus the centered jumps of size $|x|\le\rho$ in the first coordinate. Fourth moments of the remaining endpoint sums are uniformly bounded by \eqref{e:four} and the first formula, which justifies passing variances.

Choose $\rho=\rho_n\downarrow0$ slowly by diagonalization in these two formulas along a sequence of continuity radii. The centered letters now satisfy $|B_{n,i}|\le2\rho_n$, $n\Var B_{n,1}\to q_0$ and the endpoint variance tends to $\sigma^2$. Theorem~\ref{t:triplet} applied afresh gives convergence of their paths to Brownian motion with this variance rate. Use the record notation of Theorem~\ref{thm:finite} for these paths. By \eqref{e:four} and the Brownian reflection principle,
\[
 \E(M_n^2+R_n^2)\longrightarrow 2\sigma^2 .
\]
Indeed the forward maximum and the maximum relative to the endpoint have the same limiting second moment. Moreover $D_n\le2\rho_n\E(M_n+R_n)\to0$. Combine $\E(M_n^2+R_n^2)-D_n\ratio C 4T_n$ with \eqref{eq:energy} to get \eqref{e:ginterval}.

If $\sigma^2=0$, all cluster values give $q_0=0$, proving agreement. Conversely if the iid Gaussian variance is zero, the dependent $W_n$ are bounded, and every subsequence has a further convergent one by the three tests. The same inequalities force agreement. For a fixed source apply this reasoning to centered letters divided by $\sqrt n$. The iid limit is Gaussian, the dependent variance rate exists by Proposition~\ref{p:grid}, and truncating at this scale changes the centered normalized sum by $o(1)$ in second norm by Theorem~\ref{thm:finite} and the square-integrable tail. Thus the dependent tests apply. The same argument on each infinite grid in Corollary~\ref{c:interval} gives the stated replacements.
\end{proof}

\subsection{Pressure interpretation of the binary response}\label{s:pressure}
Theorem A of Gladden and Astra \cite[p.~2]{GA} already gives classical second derivatives at all real tilts for a finite alphabet and bounded concatenation defect. For the additive binary count its zero-tilt formula is exactly the following identity. We give a short independent proof so that the statistical interpretation is explicit, including differentiability in a neighborhood of zero.

\begin{proposition}
For the binary process of Section~\ref{s:risk} with $S_l=\sum_{i=1}^l X_i$, the function
$\Lambda(u)=\lim_{l\to\infty}l^{-1}\log\E e^{u S_l}$ is differentiable on $\R$ and $\Lambda''(0)=v=Q\target$.
\end{proposition}
\begin{proof}
The logarithms of the partition functions differ from their sums at a split by at most $H$. Subadditivity after adding $H$, and superadditivity after subtracting it, give existence and
$|\log\E e^{uS_l}-l\Lambda(u)|\le H$.
Let $P_l^u$ be the length-$l$ law tilted by $e^{uS_l}$ and normalized. Every $m$-window of this law lies within factors $C^{\pm4}$ of $P_m^u$ by splitting twice in numerator and denominator. Average translations over the length-$l$ sample, filling the exterior arbitrarily, and take a weak limit as $l\to\infty$ on the compact binary sequence space. Boundary fractions vanish for each fixed window. The resulting stationary law has these same comparisons for all $m$. Its adjacent factor is at most $C^{14}$ because a split of $P_m^u$ costs $C^2$ relative to the two independently tilted pieces. Thus its count variance is $O_H(m)$ by Theorem~\ref{thm:finite}. Comparing the expectation of the squared deviation from its mean transfers this bound to $\Var_{P_m^u} S_m$, uniformly in $u$. The normalized log partition functions have derivatives in $[0,1]$ with a common Lipschitz bound by this variance estimate. Compactness on compact intervals and integration show their limit is differentiable with continuous derivative and $\Lambda'(0)=p$.

Theorem~\ref{t:triplet} at scale $\sqrt l$ and Proposition~\ref{p:grid} give $(S_l-lp)/\sqrt l\Rightarrow N(0,v)$. These variables have uniformly bounded exponential moments of absolute value at every fixed argument. For a small positive argument this follows from the successive crossing proof of \eqref{e:four} with threshold $A_H\sqrt l$ and overshoot at most one. For a larger argument divide into a sufficiently large fixed number of nearly equal pieces and use the upper cut on the product of exponentials, since each normalized argument shrinks by the square root of the length fraction. Hence the exponential tests are uniformly integrable. Take $l=\lfloor A/u^2\rfloor$ with $A>0$ fixed and let $u\to0$. The centered log partition function tends to $Av/2$, and the error after dividing its per-site value by $u^2$ is at most $H/A+o(1)$. Sending $A$ to infinity gives
$\Lambda(u)=pu+vu^2/2+o(u^2)$. By convexity squeeze $\Lambda'(u)$ between secants of length $\epsilon|u|$ to either side. The resulting bound on $|\Lambda'(u)-p-vu|/|u|$ is $v\epsilon/2+o_\epsilon(1)$. Send $\epsilon$ to zero.
\end{proof}

\section{Agreement with independence for every admissible row}\label{s:universal}
Prescribe infinitesimal real marginals $\mu_n$, centers $b_n$ and nonincreasing envelopes $0\le h_n\le H$. Suppose the independent endpoints converge to a law $L$. With $Y\sim\mu_n$, put $X=\chi(Y)$, $Z=X-\E X$, and
\[
 r_n(t)=\max\big(\{1\le k<n:h_n(k)\ge t\}\cup\{0\}\big).
\]
Here $t$ denotes a height in the envelope. All radii are internal to the row.

\begin{theorem}\label{t:all}
If $L$ is nonconstant, the following assertions are equivalent.
\begin{enumerate}
\item Every sequence of stationary rows satisfying the prescribed laws and \eqref{eq:qb} has endpoint limit $L$ at the specified centers.
\item Every such sequence has the independent L\'evy path limit.
\item For every fixed $t>0$, with $r=r_n(t)$,
\begin{equation}\label{e:all}
 r/n\to0,\qquad n\E\min(Z^2,r/n)\to0.
\end{equation}
\end{enumerate}
The second condition in \eqref{e:all} can equivalently be written $nJ_r(\mathcal L(X))\to0$ at every level, or $n\bis_n(\mathcal L(X),h_n)\to0$ for the whole list. If $L$ is a point mass, all competitors have the same deterministic linear limit without these conditions.

For \emph{every} $L$, including a point mass, assertions 1 and 2 are equivalent to the following single test. Draw $Y,Y'$ independently from the untruncated law $\mu_n$ and set
\[
 w_{n,k}=\E\big[\min\{1,(n(Y-Y')^2-k+1)_+\}\big].
\]
Then the test is
\begin{equation}\label{e:raw}
 \sum_{k=1}^{n-1} h_n(k)w_{n,k}\longrightarrow0 .
\end{equation}
No centering, truncation function or prior separation of Gaussian and jump parts is needed in this formula.
\end{theorem}
\begin{proof}
By the iid version of Theorem~\ref{t:triplet}, $n\E Z^2=O(1)$. On indices where $r>0$ put $s=\sqrt{r/n}$. If the cap condition holds, $n\E[Z^2\ind_{\{|Z|\le s\}}]\to0$ and $rP(|Z|>s)\to0$. Center both parts separately. In the iid sum of length $r$ divided by $s$, the small part tends to zero in second norm, and the large part costs at most
$2\sqrt{nr}\E[|Z|\ind_{\{|Z|>s\}}]=o(1)$ in first norm by Cauchy--Schwarz. This gives $nJ_r\to0$.

Conversely, the latter condition gives first-norm convergence to zero of that scaled iid sum. For $D=Z-Z'$ with an independent copy, $f(u)=\E e^{iuD/s}\in[0,1]$. Symmetrizing gives $f(u)^r\to1$ uniformly for $|u|\le1$, hence $\sup_{|u|\le1}r(1-f(u))\to0$ by $f^r\le e^{-r(1-f)}$. Integration and $1-\sin x/x\gtrsim\min(1,x^2)$ yield $r\E\min(1,D^2/s^2)\to0$. Write $Z=U+V$ with $U=\E[D\ind_{\{|D|\le s\}}\mid Z]$. Then $n\E U^2\to0$ and
\[
 ns\E|V|\le\sqrt{n\E D^2}\sqrt{rP(|D|>s)}\to0 .
\]
Use $\min(Z^2,s^2)\le2U^2+2s|V|$. All tests vanish at $r=0$.

Levels below $t$ cost at most $2tn\Var X$ in $n\bis_n$. Higher levels have radii at most $r_n(t)$ so \eqref{e:group} controls them all by $O_H(nJ_{r_n(t)})$. Conversely if $r_n(t)>0$ some level in $(t/2,t]$ reaches at least that radius. This proves the equivalence of the simultaneous numerical tests. The radius condition gives \eqref{e:macro}, so the upper half of Theorem~\ref{t:extreme} and \eqref{e:cal} give sufficiency.

There is a shorter direct sufficiency proof given only the grid estimate. At fixed $t$ split $Z$ at $s=\sqrt{r/n}$ and center both parts. The small part has $n$ times its variance tending to zero, so its whole sum vanishes in second norm by Theorem~\ref{thm:finite}. The other part $V_0$ has $n\Var V_0=O(1)$ and $nr(\E|V_0|)^2=o(1)$ by the large-part estimate above. The off-diagonal terms in $nP_{r,n}$ for $V_0$ thus cost $o(1)$ by \eqref{e:pair}, since each site has at most $4r$ partners. Replacing the rule by the full variance costs $O_H(t)n\Var V_0$ by \eqref{e:grid}. At $r=0$ use \eqref{e:grid} directly. Sending $t$ to zero proves \eqref{e:cal}. For a point mass, $n\Var X\to0$ and $nP(|Y|>1)\to0$. The maximal estimate and a union bound give the deterministic path directly.

To verify the single test, its left side equals
\[
 \int_0^H \E\min\{n(Y-Y')^2,r_n(t)\}\,dt
\]
by summing the successive increments of $r\mapsto\min(n(Y-Y')^2,r)$. The integrand is decreasing and uniformly bounded by $2n\Var X+2nP(|Y|>1)$, by separating the event that both letters have size at most one. Thus \eqref{e:raw} is equivalent to vanishing of the integrand at every fixed positive height, by monotonicity in one direction and dominated convergence in the other. The bound tends to zero in the point-mass case. For nonconstant $L$ the integrand cannot vanish along a subsequence with $r_n(t)\ge cn$ for $c>0$. Otherwise $n\E\min(1,(Y-Y')^2)\to0$ there. The symmetrized independent endpoint then tends to zero by discarding differences larger than one and using the second moment of the symmetric remainder. Its limit must instead be the difference of two independent draws from $L$, which is nondegenerate. For $r=o(n)$ replacing $Y-Y'$ by $Z-Z'$ in the integrand costs at most $2rP(|Y|>1)=o(1)$. The cap test for $Z$ implies that for $Z-Z'$ by the triangle inequality and truncation, and the converse was proved by the $U,V$ split above. This proves the numerical equivalence even when $\chi$ is zero on the jump support.

We prove necessity at the endpoint. Suppose first that for some fixed $t>0$ we have $r=o(n)$ but $nJ_r$ stays bounded below on a subsequence. For $r\ge16$ take $s=\lfloor r/8\rfloor$ and the accepted pairs of halves of length $s$ in Section~\ref{s:local}, now tilting the iid $Y$ letters by $1+\theta f_1f_2$ with
\[
 f=(\sgn T-\E\sgn T)/2,\qquad T=\sum_{i=1}^s(\chi(Y_i)-\E X).
\]
A sufficiently small fixed $\theta>0$ works since $8s\le r$ and the height through $r$ is at least $t$. For $1\le r<16$ use the adjacent matching with $s=1$. The conditional mean of every letter score is unchanged. By exchangeability each cross covariance has nonnegative sign and every complete block adds $2\theta(\E|T|/2)^2$ to the variance. With expected complete count $\gtrsim n/s$, the excess is at least $c\theta nJ_s\gtrsim\theta nJ_r$ by \eqref{e:group}. These competitors have independence beyond $r$ and hence satisfy \eqref{e:macro}. Equation~\eqref{e:cal} excludes agreement. This part needs just one scale.

Now suppose $r\ge cn$ along a subsequence for some $c,t>0$. The truncation may vanish on the jump support. Choose $u$ with $0<|\widehat L(u)|<1$, possible by infinite divisibility and nonconstancy. Take $0<8\delta<c$, $s=\lfloor\delta n\rfloor$ and $\varphi=\E e^{iuY}$. On an iid half $A$ of size $s$ set
\[
 P_I=\prod_{i\in I}\frac{e^{iuY_i}}{\varphi},\qquad F=\overline{P_A}-1
 \quad (I\subseteq A).
\]
Since $|\varphi|^n\to|\widehat L(u)|>0$, these variables are uniformly bounded eventually. Independence gives
\[
 \E F=0,\qquad \E[F P_I]=|\varphi|^{-2|I|}-1\ge0 .
\]
On the same length-$2s$ construction use two \emph{separate} real densities $1+\theta K_j$ with $K_1=\Re(F_1 F_2)$ and $K_2=\Im(F_1 F_2)$, subscripts on $F$ denoting the halves. Either integrates to one over either half. Uniform boundedness and Section~\ref{s:local} give a common fixed interval of admissible small $\theta$.

For each law divide its centered endpoint characteristic function by the iid one. The deterministic centering cancels. Conditional on the starts the ratio is a product over intersected blocks of factors
$1+\theta\E[K_j P_I P_J]$, with $I,J$ the observed parts of their halves and expectation under the reference law. All other sites contribute one. Write $D_j$ for the derivative of the averaged ratio at zero. Combining only the derivatives, $D_1+iD_2$ is the expected sum of
\[
 (|\varphi|^{-2|I|}-1)(|\varphi|^{-2|J|}-1).
\]
Every term is nonnegative, including clipped boundaries. There are $\gtrsim n/s$ complete blocks in expectation, each contributing a quantity tending to $(|\widehat L(u)|^{-2\delta}-1)^2>0$. Thus one derivative has modulus bounded below uniformly. The number of intersected blocks is bounded in terms of $\delta$, so expanding the product gives a uniform $O_\delta(\theta^2)$ remainder, with constants also depending on the frequency and limit. Select the stronger real tilt in each such row. Small fixed positive $\theta$ separates the endpoint functions from their iid values. In either failure case use iid rows at all remaining indices. This disproves universal endpoint agreement and finishes the proof.
\end{proof}

\begin{example}
For Bernoulli $p_n\le1/2$ at the independent standard deviation with $np_n\to\infty$, the test is $p_n r_n(t)\to0$ at every height. At unit scale with $np_n\to\lambda\in(0,\infty)$ it is $r_n(t)=o(n)$. Both follow from the binary $J_r$ formula. A singleton first moment can mislead. Add a fair sign of size $n^{-1/10}$ to an independent sparse fair sign of size $n^{1/4}$ present with probability $n^{-1/2}$ and divide by $\sqrt n$. The iid limit is standard Gaussian by \eqref{e:trip}. At $r=\lfloor n^{1/3}\rfloor$, $nr(\E|X|)^2$ diverges but $nJ_r\lesssim n^{-1/5}+rn^{-1/2}\to0$, by the triangle inequality, variance for the dense part and first moments for the sparse part.
\end{example}

\begin{example}[Mixing only on the row scale]
Take odd $s\sim\sqrt n$, fixed positive height through $8s$ and zero later. The independent Gaussian limit is universal for $p_n=n^{-3/4}$. For fair signs at scale $\sqrt n$, use the paired halves construction with test the sign of the half sum and a sufficiently small fixed $\theta>0$. Let $\rho=(1-1/(2s))^{2s}/(2s)$ and let $T_s$ be an iid fair sign sum. Each complete block adds $2\theta(\E|T_s|)^2/n$ to the variance of the scaled sum. At most two clipped blocks cost $O(s/n)$ by nonnegativity of cross entries. Thus
\[
 W_n=1+2\theta\rho(\E|T_s|)^2+O(s/n)\longrightarrow1+2\theta/(\pi e)
\]
by the iid CLT and uniform integrability. Theorem~\ref{t:triplet} gives this Brownian variance. Reversing the tilt reverses the correction.

For each fixed separation $k$, take two $s$-windows with this separation. With probability bounded below a start lies within $s/4$ of the first window's beginning, by summing the mutually exclusive start probabilities. Eventually at least half of each window then lies in the corresponding tilted half. Every aligned pair has conditional covariance $\theta(\E|T_s|/s)^2$, and all others are nonnegative for the positive tilt. Hence the covariance of window sums each divided by $\sqrt s$ stays bounded below by a positive constant independent of fixed $k$ in the limit. By \eqref{e:four}, clipping both at a sufficiently large common constant retains a positive covariance. The bounded-test inequality for $\alpha$ rules out uniform decay in site distance, while \eqref{e:macro} holds.
\end{example}

\section{Two omissions in Samur's invariance principle}\label{s:sam}
This section uses forward $\phi$-mixing, with no likelihood comparison imposed. We recall the formulation of Samur \cite[Theorem 3.2, Corollary 3.3 and p.~252]{Sam}. For stationary finite rows in a separable Banach space, assume $\sup_n\phi_n(k)\to0$. With the row length denoted by $n$, write $S_{n,j}=\sum_{i=1}^j X_{n,i}$, including any per-letter centering. Start with \emph{any} proposed endpoint law. Samur's four tests are
\begin{align*}
 \text{(a)}\quad &S_{n,n}\text{ converges in law to that endpoint},\\
 \text{(b)}\quad &S_{n,r_n}\to0\text{ in probability for every }r_n=o(n),\\
 \text{(c)}\quad &\sup_n nP(\|X_{n,1}\|>x)<\infty\quad(x>0),\\
 \text{(d)}\quad &nP(\|X_{n,1}\|>x,\ \|X_{n,1+j}\|>x)\to0
                    \quad(x>0,\ j\ge1\text{ fixed}).
\end{align*}
By \cite[Theorem 3.2, p.~249]{Sam}, these are equivalent both to (a) plus path relative compactness, and to infinite divisibility of the proposed law together with $J_1$ convergence to the associated L\'evy path. Infinite divisibility is a conclusion. Corollary 3.3(i) there already removes (d) under a common upper adjacent relative bound, since (c) then gives a pair probability $O_x(n^{-2})$. Corollary 3.3(ii) removes (c) if $\sup_n\phi_n(1)<1$. The questions immediately below that corollary on p.~252 ask about removing (b), called $(*)$ there, or (c) separately in the general case, retaining the other tests.

In the report \cite[pp.~9--11, before Lemma 3.2]{SamReport}, Samur already obtains relative compactness up to deterministic translations with only point masses as limit points for short sums under endpoint convergence and infinitesimality. Remark 3.4.3.2 of \cite[p.~254]{Sam} gives a sufficient additional uniform bound on short-sum tails. A remaining issue is to control the translations. We use all lengths on the same row, which also allows mere tightness of the endpoint.

\begin{theorem}[Short sums]\label{t:sam}
Suppose only that interval sums are stationary in law within each row and the endpoints are tight. Let $g_n=o(n)$ be nonnegative integers with
\[
 \max_{0\le j\le g_n}P(\|S_{n,j}\|>x)\to0\qquad(x>0).
\]
Assume the joint law across any gap of $g_n$ omitted sites differs from the product of its two window marginals in total variation by $o(1)$ uniformly. In a separable Hilbert space it suffices that $\alpha_n(g_n+1)\to0$. Then the entire family of partial sums is tight and (b) holds. If the endpoints converge, all finite-dimensional distributions converge to those of the corresponding process with stationary independent increments.
\end{theorem}
\begin{proof}
Suppress the row index. For $j\le n-g_n$ remove $g_n$ sites after the first $j$. The sum of the remaining pieces is uniformly tight by the endpoint and gap hypotheses. The same holds after making the two pieces independent, by the total variation assumption.

In the Hilbert case the actual and independent sums have characteristic functions at every continuous linear functional differing by at most $16\alpha_n(g_n+1)$. Integrate the functional against a centered Gaussian vector of covariance $2tP$ for any finite-rank orthogonal projection $P$. This transfers the tests $e^{-t\|Px\|^2}$ with the same error. Increasing projections and dominated convergence allow the identity and the orthogonal complements of initial basis segments. For threshold $b>0$ use
\[
 \ind_{\{\|Px\|>b\}}\le (1-e^{-\|Px\|^2/b^2})/(1-e^{-1}).
\]
Tightness of the original sums gives tight norms and uniformly vanishing projection tails, by uniform convergence of the projections on compact sets. The bounded exponential tests transfer both properties to the independent sums, treating finitely many early rows separately for each tolerance. A norm bound and bounds $2^{-j}$ on a sequence of complementary tails with summable probability budgets give a compact containment set, since that closed set admits finite nets of every precision.

Keeping the second independent piece and resampling the first proves tightness of $S_j-S'_j$ uniformly for independent copies. For $j>n-g_n$ subtract the final short piece from the endpoint to get the same conclusion. Condition on the copy to choose a single compact $K$ and centers $x_{n,j}$ with
$P(S_j-x_{n,j}\in K)>9/10$. Enlarge $K$ to allow $x_{n,0}=x_{n,n}=0$. With $x_j=x_{n,j}$, the concentration events for the first $i$ letters, the next $j$ and their union have positive intersection when $i+j\le n$. Stationarity of sums gives
\[
 x_{i+j}-x_i-x_j\in D:=K+K-K .
\]
For $i+j\ge n$ write $i=(i+j-n)+(n-j)$ and use $x_n=0$. Subtracting two defects shows that $x_{i+j\bmod n}-x_i-x_j$ belongs to the fixed compact $D\cup(D-D)$. Average over $j=0,\ldots,n-1$. The two translated lists cancel, placing every $-x_i$ in the closed convex hull of this compact set. That hull is compact by taking convex hulls of finite nets and using completeness. We have obtained a fixed compact set $K_0$ carrying more than $9/10$ of each partial-sum law. For any compact difference set $K_1$,
\[
 P(S_j\notin K_0+K_1)P(S'_j\in K_0)\le P(S_j-S'_j\notin K_1).
\]
This upgrades tightness to every confidence level.

Let $\lambda$ be a subsequential limit of $S_{n,r_n}$ for $r_n=o(n)$. For every fixed integer $p$ fit $p$ pieces of length $r_n$ separated by the same gaps into the row. The sum tends to $\lambda^{*p}$ by total variation, or by joint tightness and factorization of linear characteristic functions in the Hilbert case. The gaps vanish in probability. Thus all powers belong to one weakly compact closure of the partial-sum laws. Project onto any real continuous linear functional. Tight powers give characteristic functions uniformly close to one near zero, forcing modulus one there for the original projected law. The projection is constant by symmetrization, and the constant must be zero by tightness of its multiples. A countable separating family of functionals exists by separability and Hahn--Banach. Hence $\lambda$ is the point mass at zero. This proves (b), equivalently \eqref{e:short} for these sums by stationarity.

With converging endpoints extract joint laws on any finite partition, using the tight partial sums. Removing $g_n$ sites at each internal cut costs $o_P(1)$. The gap comparison factors the characteristic functions, so every limit has independent increments, stationary in law by rounding and (b). On the partition into $p$ equal pieces the common limiting increment law is a $p$th convolution root of the endpoint law. Thus the endpoint is infinitely divisible. Each root is unique, since on any real linear projection the endpoint characteristic function never vanishes and its continuous root starting at one is unique. Linear functionals determine laws on the separable space. This gives the same joint limits on all rational partitions. Approximation by rational times using \eqref{e:short} determines the limits at arbitrary times and gives stochastic continuity. This argument alone gives no path tightness.
\end{proof}

Indeed under uniform forward $\phi$ decay, one-site infinitesimality allows $g_n\to\infty$ sufficiently slowly by a union bound for every fixed length and diagonalization. Conditional probabilities of future events given the past differ from their unconditioned probabilities by at most $\phi_n(g_n+1)$ almost surely. First use a countable generating algebra and then approximation under both measures to obtain a common full-measure set. Integration gives the required total variation bound. Since (c) implies infinitesimality, (a),(c) alone give (b) in Samur's setting. Consequently (a),(c),(d) are necessary and sufficient for Samur's path conclusion. This also answers the question before Lemma 3.2 of the report. In the Gaussian case the intensity tending to zero at every threshold implies (c) and (d), so (a) with these vanishing intensities suffices in \cite[Corollary 3.5(1), Remark 3.6.5]{Sam}. The Gaussian conclusion includes convergence of the polygonal paths in the uniform topology by that corollary.

For clarity, the translation step also has a scalar proof if one grants the older result up to translations. For any sequence of norm-one real functionals $\ell_n$ let $z_j(u)=\E\exp(iu\ell_n(S_{n,j}))$. Uniformly for $i+j\le n$ and bounded $u$,
\[
 z_{i+j}(u)=z_i(u)z_j(u)+o(1).
\]
Indeed drop the first $\min(j,g_n)$ letters of the second piece. Their characteristic-function cost vanishes uniformly by the gap assumption, both before and after factoring the two remaining pieces, which costs $O(\alpha_n(g_n+1))$. Tight endpoints keep $z_n$ within $1/4$ of one on a common interval $[-u_0,u_0]$, so every $|z_i|$ is at least $1/2$ there eventually by splitting at $i$. The continuous logarithms starting at zero therefore have additive defect $o(1)$ uniformly on that interval. The ratios are uniformly close to one, and continuity from zero fixes the branch. Subtract $(j/n)\log z_n$ and use the same wrapping and averaging as above. The residual is uniformly $o(1)$, so $z_{r_n}\to1$ there for $r_n=o(n)$. Integration over this interval, using $1-\sin x/x$ bounded away from zero off each neighborhood of zero, gives $\ell_n(S_{n,r_n})\to0$ in probability. On any subsequence with translated short sums converging to a point, absorb that point into the translations and take norming functionals for the resulting centers. The norms of the centers must tend to zero. This gives (b) from Samur's translated compactness. The direct compact-set proof also establishes the stronger assertions of Theorem~\ref{t:sam}.

\begin{theorem}[Forward envelopes]\label{t:forward}
Let $1\ge f(k)\downarrow0$ be nonincreasing. Among stationary rows with $\phi_n(k)\le f(k)$, conditions (a),(b),(d) imply (c) for every such array if and only if
\[
 f(1)<1 \qquad\text{or}\qquad f(g)=0\ \text{for some finite }g.
\]
A separate sufficient hypothesis is that the reverse coefficient is uniformly at most $1-c$ for some $c>0$ at one fixed separation $g$.
\end{theorem}
\begin{proof}
If (c) fails, on a subsequence $p=P(\|X_{n,1}\|>x)\to0$ by (b) while $np\to\infty$ for some $x>0$. Call this event a hit. Use $l=\lfloor\delta/p\rfloor=o(n)$ letters with $\delta$ small and fixed. All deterministic interval sums therein are small in probability uniformly by (b) and stationarity.

For $f(1)<1$, the case already covered by \cite[Corollary 3.3(ii)]{Sam}, a prefix excursion above $x/2$ has probability tending to zero. At first crossing the remaining sum has norm at most $x/4$ with conditional probability at least $1-f(1)-o(1)$, and apply (b) at $l$. Any hit forces such an excursion. Yet given a hit the probability of any later hit is at most $lp+f(1)$. The disjoint last-hit events have total probability at least $lp(1-lp-f(1))$, a contradiction for small $\delta$. This part omits (d) too.

Under the reverse assumption choose $G$ with $f(G)<c/8$ and $\delta<c/8$. Conditional on a hit at $i$, demand no hit and a sum of norm at most $x/4$ on the portion through $i-g$. Failure costs at most $1-c+lp+o(1)$ by reverse conditioning on the single hit event. The same requirement from $i+G$ on costs at most $f(G)+lp+o(1)$. Clip both portions to the interval. Demand also that every remaining neighbor other than $i$ have norm at most $x/(4(g+G))$. For this finite list the conditional failure probability is $o(1/n)/p=o(1)$ by (d) at the smaller threshold. The requirements leave a positive conditional probability bounded away from zero. They force a unique hit and an endpoint norm exceeding $x/4$. Summing over the disjoint positions contradicts (b) as $lp\to\delta$. Independence at one forward separation implies the reverse condition there.

For the converse let $f(1)=1$ with $f(k)>0$ for all $k$. Put $q_L=\min(1/2,f(L+1)/2)$ for integers $L\ge2$. Choose $L=L(n)\to\infty$ so slowly that $nq_L^L\to\infty$. For instance use the largest $L\le\log_2 n$ with $q_L^L\ge n^{-1/2}$, using independent initial rows when necessary. In a stationary iid Bernoulli-$q_L$ stream let $A_i$ be the success run ending at $i$, capped at $L$. Independently take iid fair signs $Z_i$ and set
\[
 X_{n,i}=Z_i/\sqrt n+(A_i-A_{i-1})/L .
\]
This uses a capped version of the reset walk of Montero and Villarroel \cite[preprint, (11)]{MV} in the telescoping form of \cite[Remark 3.6.5]{Sam}. Telescoping and $P(A_i\ge j)\le2^{-j}$ give (a) with standard normal endpoint and (b). Given any positive past event through zero, couple to an unconditional history with identical positive-time bits and signs. A failure in sites $1,\ldots,k-1$ erases all history for the whole future starting at $k$. Thus $\phi_n(k)\le q_L^{k-1}\le f(k)$ for $2\le k\le L$, and the coefficient vanishes for $k>L$. Every fixed-size jump eventually requires a reset following at least $xL/2$ successes at threshold $x$. Two such resets at any fixed lag are eventually impossible. This gives (d), whereas full resets with probability $(1-q_L)q_L^L$ violate (c) at threshold $1/2$. This rebuilding time preserves (d). It distinguishes the example from Samur's differenced iid spikes, where one spike can give two successive large increments. Already $q_L=1/2$, $L=\max(2,\lfloor(\log_2 n)/2\rfloor)$ works for the particular envelope $2^{1-k}$. By the necessity direction of Samur's theorem the paths in these examples fail to be relatively compact.
\end{proof}
Thus the general answer for (c) is negative. A common finite cutoff and finite dependence separately in each row have different consequences. The reverse condition is sufficient for an individual array. The necessity statement concerns the whole class with a given forward envelope. In another problem, Okechukwu \cite[Theorem 1.1]{Oke} gives the boundary $\sum_{j\ge1}f(2^j)/\sqrt j<\infty$ for a universal Brownian conclusion at the actual standard deviation for fixed centered stationary square-integrable sequences with diverging sum variance. Here endpoint convergence is given and the rows may change. For a different separation between a central limit theorem and path convergence under absolute regularity of a fixed sequence see Giraudo and Voln\'y \cite[Theorem A]{GV}.

\section{Signed errors in joining words}\label{s:joins}
Let $F(I)$ be a real measurable function of the letters in an interval, with the same rule at all translates of each length. Set $F(\varnothing)=0$ and write $Y_i=F(\{i\})$. There is no external randomness shared between words. For positive lengths put
\[
 D_{j,k}=F([1,j+k])-F([1,j])-F([j+1,j+k]).
\]
For a stationary row with adjacent comparison $C$ and a scale $a>0$ define
\begin{equation}\label{e:clip}
 \delta^2=\sup_{j+k\le n}\E[1\wedge(D_{j,k}/a)^2],\qquad
 c_{n,a}=\sum_{i\ge1,\ 2^i\le n}2^{-i}\E\big[\, [D_{2^{i-1},2^{i-1}}/a]_1\,\big],
\end{equation}
where $[x]_1=\max(-1,\min(x,1))$. Empty sums and suprema are zero. The expectation is taken after clipping. Dyadic decompositions of defects occur in Mathieu and Sisto \cite[Section 4]{Mathieu} and P\'eneau \cite[Lemma 1.4]{Pen}. Here clipping accommodates signed errors with no finite moments.

\begin{theorem}\label{t:join}
For changing rows and scores with common $C$, if $n\delta^2\to0$, then
\[
 \max_{m\le n}\left|\frac{F([1,m])-\sum_{i=1}^mY_i}{a}-mc_{n,a}\right|\to0
 \quad\text{in probability}.
\]
This threshold is sharp as a uniform guarantee for scores allowed independent auxiliary marks.
\end{theorem}
\begin{proof}
At a fixed length $m$ merge aligned pairs, then aligned blocks of length two, and so on. At level $i$ this uses $\lfloor m/2^i\rfloor$ disjoint blocks. Join the at most $1+\log_2 m$ remaining binary pieces in order. Clipping all scaled defects changes the answer with probability at most $n\delta^2$. The centered sum at level $i$ has second norm at most $K_H\delta\sqrt{m/2^i}$ by Theorem~\ref{thm:finite} on this stationary grid. The error in replacing each count by $m2^{-i}$ costs at most $\delta$ per level, including unused levels. Each final join costs at most $\delta$ in second norm after clipping. Thus the clipped discrepancy has second norm $O_H(\sqrt n\,\delta)$ uniformly over deterministic subintervals with the same slope.

Call the discrepancy on a word its error. At the first prefix with absolute error greater than $3x$, the remaining suffix has absolute error at most $x$ except with probability $o(1)$, by the upper cut applied at each deterministic crossing time and the uniform bound just proved. With zero defect at empty ends, the chance that any final split has $|D_{j,n-j}|>ax$ is at most $n\delta^2/(1\wedge x^2)$. Off these events such a prefix forces terminal absolute error greater than $x$, of probability $o(1)$. This proves the maximal assertion.

Along any subsequence allowing a cap at least $c/n$, add independent fair signs $\xi_i$ to the alphabet. On $[l,r]$ add $a\sqrt{c'/n}\sum_{i=l}^{r-1}\xi_i$ to the letter sum with $0<c'\le c$. Each join adds exactly one mark, the slope is zero and the extra term converges to Brownian motion of variance rate $c'$. Replacing the scaled marks by symmetric unit spikes of probability $c'/n$ gives a compound Poisson limit. Both follow from the iid tests in Theorem~\ref{t:triplet}, with omission of the last mark amounting to a one-step delay (the final spike probability tends to zero). In particular even zero base letters do not have the claimed approximation. For an individual score a large defect can telescope. For example use a fair first sign on words of length at least two and zero otherwise. The clipped slope is zero by symmetry and every diverging scale suffices, even though the two-letter join alone costs $1/a^2$ for $a\ge1$.
\end{proof}

For stationary sums Berkes and Philipp \cite[Theorem 1]{BP} obtain attraction to a Gaussian on some subsequence from a marginal tail condition and $\phi(1)<1/4$. Our next question fixes the lengths, scales and centers in advance and allows general limiting laws.

\begin{corollary}[Partial attraction of a fixed score]\label{c:partial}
Fix a stationary infinite source with both adjacent bounds and a word score with $\E Y^2=\infty$ for its one-letter law. Along any sequence $n\to\infty$, $a=a_n\to\infty$ suppose
\begin{equation}\label{e:little}
 e=e(a)=\E(1\wedge(Y/a)^2),\qquad \delta^2=o(e).
\end{equation}
For any deterministic $b_n$ in scaled units, with $m=\lfloor nt\rfloor$, consider
\begin{equation}\label{e:partial}
 F([1,m])/a-m c_{n,a}-mb_n/n,\qquad
 \sum_{i=1}^m Y_i^*/a-mb_n/n .
\end{equation}
Convergence at time one of either process implies $J_1$ convergence of both to the same L\'evy law, including degenerate limits.
\end{corollary}
\begin{proof}
Monotone convergence gives $a^2e\to\infty$. Splitting at $|Y|=K$ gives
\[
 \limsup_{a\to\infty}
 \frac{\E(1\wedge |Y|/a)}{\sqrt e}
 \le\limsup_{a\to\infty}\left(\frac{K}{a\sqrt e}+\sqrt{P(|Y|>K)}\right)=\sqrt{P(|Y|>K)} .
\]
Send $K$ to infinity to obtain $\E(1\wedge |Y|/a)=o(\sqrt e)$. For an independent copy $Y'$,
\begin{equation}\label{e:diff}
 \E(1\wedge ((Y-Y')/a)^2)\gtrsim e .
\end{equation}
Indeed restrict to $|Y'|\le K$ of positive probability and $|Y|>2K$. The discarded contribution to $e$ from $|Y|\le2K$ is $O(K^2/a^2)=o(e)$.

We show that tightness at time one on either side forces $ne=O(1)$. On the independent side symmetrize and apply Lemma~\ref{l:activity} and \eqref{e:diff}. On the score side fix any deterministic $m\le n$. Write $t_n=nc_{n,a}+b_n$. Let $U_m,V_{n-m}$ denote the scores on the first and second blocks divided by $a$, and use a tilde for independent block laws. For every $K>0$,
\[
 \begin{split}
 \Prob(|\widetilde U_m+\widetilde V_{n-m}-t_n|>K+1)
 &\le C\Prob(|U_m+V_{n-m}-t_n|>K+1)\\
 &\le C\{\Prob(|F_n/a-t_n|>K)+\delta^2\}.
 \end{split}
\]
Here $F_n=F([1,n])$. The first inequality needs the lower cut. At $m=n$ take the second block to be zero. The bound is uniform over deterministic splits and $\delta^2=o(e)\to0$. Resample $\widetilde U_m$ independently while keeping $\widetilde V_{n-m}$. Subtracting the two tight sums cancels $t_n$ and the second block. This proves uniform tightness of $(F([1,m])-F'([1,m]))/a$ for independent copies.

If $ne\to\infty$ on a subsequence choose an intermediate length
\[
 m=\min\{n,\lfloor(e\delta^2)^{-1/2}\rfloor\},
\]
taking $m=n$ for $\delta=0$. Then $me\to\infty$ since both $ne$ and $\sqrt{e/\delta^2}$ diverge, while $m\delta^2\le\sqrt{\delta^2/e}\to0$. The cap supremum for this shorter row is at most the original $\delta^2$, so Theorem~\ref{t:join} applies to both copies at length $m$ with the same scale $a_n$. The two slopes are now $c_{m,a_n}$ and cancel exactly. No comparison to $c_{n,a_n}$ is required. Hence the sum of $m$ letters $(Y_i-Y'_i)/a$ is tight. This symmetric infinitesimal row has adjacent factor $C^2$. Lemma~\ref{l:activity} bounds $m$ times the left side of \eqref{e:diff}, contradicting $me\to\infty$. This use of endpoint tightness needs no mixing rate.

Now $ne=O(1)$ gives $n\delta^2\to0$. By Theorem~\ref{t:join} we can work on the original path with its actual scaled letter sum. Choose a vanishing relative envelope for this fixed source by \cite[Theorem 4.1(2)]{Bradley}. For $X=\chi(Y/a)$ we have $n\Var X=O(1)$ and $n(\E|X|)^2=o(1)$ by the split above. At each fixed positive lag the covariance times $n$ tends to zero by \eqref{e:pair}. For a fixed cell size $l$, $P_{l,n}$ retains only lags at most $2l$, so $n(P_{l,n}-\Var X)\to0$. Equation~\eqref{e:grid} then gives \eqref{e:cal} by sending $l\to\infty$. Theorem~\ref{t:triplet} transfers convergence in either direction. Bounded $ne$ alone was used for comparison and does not preclude escape of jump mass to infinity.
\end{proof}

\subsection{A zero variance rate with growing errors}
\begin{proposition}\label{p:rigid}
On a fixed stationary source with common adjacent factor $C$, assume $F_1\in L^2$ and
\[
 \E|D_{j,k}|\le B,\qquad \|D_{j,k}\|_2\le K(1+j+k)^\gamma,
 \qquad 0\le\gamma<1/2 .
\]
Then $w=\lim_n\Var F_n/n$ exists, where $F_m=F([1,m])$. If $w=0$ then
$\sup_m\E|F_m-\E F_m|\le K_{H,\gamma} B$, independently of $K$.
\end{proposition}
\begin{proof}
For a fixed $m$, form a sum of centered disjoint $m$-word scores. Its variance per block tends to $w_m$ by Proposition~\ref{p:grid} and the fixed-source mixing assertion. Compare $F_n-\E F_n$ to this sum over $\lfloor n/m\rfloor$ blocks. The final incomplete block has bounded second norm for fixed $m$, and joining it costs $O(K(1+n)^\gamma)$. In the binary merging of full blocks, the norm of the centered level $i$ divided by $\sqrt n$ is at most
$K_H K(2^i m)^{\gamma-1/2}$ by Theorem~\ref{thm:finite}. The at most logarithmically many remaining joins cost $O(K(1+n)^\gamma\log(2n))$ before division, negligible for fixed $m$. Therefore
\[
 \limsup_n\left|\sqrt{\Var F_n/n}-\sqrt{w_m/m}\right|
 \lesssim_\gamma K m^{\gamma-1/2}.
\]
The right side tends to zero, proving existence. If $w=0$, $w_m\ge L(C)\Var F_m$ implies $A_m=\E|F_m-\E F_m|=O(m^\gamma)$.

For a centered stationary grid of $k$ letters $X_i$ with partial sums $S_j$, we need
$\E|S_k|\ge c_H\sqrt k\,\E|X_1|$. In the notation of Theorem~\ref{thm:finite}, summing \eqref{eq:partition} through length $k-1$ gives
$(\sum_{i<k}A_i^{\rm rec})(\sum_{i<k} B_i^{\rm rec})\ge k/C$, with superscripts denoting its two record probabilities. On each terminal record the next positive step raises the maximum by that step. Lower comparison gives $\E M_k$ at least $\E|X_1|/(2C)$ times either sum, using the dual equality. Also $\E|S_j|\le C\E|S_k|$ by lower comparison and Jensen on the independent suffix. At first crossing of $x$ the remaining sum is at least $-2C\E|S_k|$ with conditional probability at least $1/(2C)$ by lower comparison and Markov's inequality. Integrating above $2C\E|S_k|$ gives $\E M_k\le4C\E|S_k|$, proving the claim.

Apply this to $k$ centered $m$-word scores, now paying only mean costs for joins. Then
$c_H\sqrt k\, A_m\le A_{km}+2(k-1)B$. Choose fixed $k$ with $c_H\sqrt k>\max(1,k^\gamma)$. Iteration kills the terminal term by $A_m=O(m^\gamma)$ and leaves at most $2(k-1)B/(c_H\sqrt k-1)$.
\end{proof}

\section{Partial attraction and rigidity for real matrix products}\label{s:matrix}
Let $(A_i)_{i\in\mathbb Z}$ be a fixed stationary process of real invertible $d$ by $d$ matrices with both adjacent bounds. Products follow time from right to left, $B_m=A_m\cdots A_1$, $B_0=I$. Use Euclidean norms and write $\rho$ for spectral radius. Assume the marginal support generates a strongly irreducible semigroup, meaning no finite union of nonzero proper linear subspaces is invariant. No proximality is required in the transfer theorem.

For successive products $U,V$ put
\[
 \Delta(U,V)=\log\frac{\|U\|\|V\|}{\|VU\|},\qquad
 N(A)=\log(\|A\|\|A^{-1}\|),\qquad p(x)=P(N(A_1)>x).
\]
We isolate the geometric input, including its uniformity in the absence of moment assumptions.

\begin{lemma}\label{l:geometry}
For constants $K,c>0$ depending on the matrix law, put
\[
 T(x)=K\sum_{j\ge1}e^{-cj}p(x/(Kj))^2.
\]
For every deterministic cut between consecutive words,
$P(\Delta(U,V)>x)\le T(x)$ for $x>0$. There are events $E_m$ with $P(E_m)\le Ke^{-cm}$ such that
\[
 P(\log\|B_m\|-\log\rho(B_m)>x,\ E_m^c)\le T(x)
\]
after increasing constants if necessary. For any fixed unit vector $v$,
$\inf_{m\ge1}\|B_mv\|/\|B_m\|>0$ almost surely. The probability of this infimum falling below $\epsilon$ tends to zero uniformly over deterministic $v$, also for the reversed transposed process.
\end{lemma}
The proof is in Appendix~\ref{a:matrix}. P\'eneau \cite[Theorems 1.1--1.3]{Pen} gives stable-domain transfer for iid strongly irreducible proximal special linear products over local fields and the cancellation estimates including a squared tail. Thus the iid norm implication in that domain already has a direct route. In the real stationary setting we supply the geometric argument to keep the transfer independent of any unproved extension of that result. The additional normalization issue is the converse at each chosen subsequence and scale. Related results in other settings include joint stable and local limits with directions for iid nonnegative matrices \cite{ML}, and second-moment converses for ordinary central limit theorems for random walks on hyperbolic and Teichm\"uller spaces \cite{Choi}.

\begin{theorem}\label{t:matrix}
Assume now $A_i\in SL(d,\R)$ and $\E Y^2=\infty$ for $Y=\log\|A_1\|$. Use $F_m=\log\|B_m\|$ in \eqref{e:clip}. For every subsequence of lengths, every $a=a_n\to\infty$ and every $b_n\in\R$, the four processes, with $m=\lfloor nt\rfloor$,
\begin{align*}
 &\frac{\log\|B_m\|}{a}-mc_{n,a}-mb_n/n,\qquad
 \frac{\log\rho(B_m)}{a}-mc_{n,a}-mb_n/n,\\
 &\frac{\log\|B_m v\|}{a}-mc_{n,a}-mb_n/n,\qquad
 \frac{\sum_{i\le m}Y_i^*}{a}-mb_n/n
\end{align*}
for any fixed unit $v$ chosen independently of the process have equivalent endpoint convergence. Whenever one converges at time one, all converge in $J_1$ to the same L\'evy law given by the independent tests \eqref{e:trip}. The original product processes, including any finite list of fixed vectors, converge jointly to identical paths in law. The iid comparison is a statement in distribution.
\end{theorem}
\begin{proof}
The product of the singular values is one, so $Y\ge0$ and $N(A_1)\le dY$. The signed defect is $-\Delta$. Put $e=\E(1\wedge(Y/a)^2)$ as in \eqref{e:little}. For every fixed $M>0$, integrating the common tail up to $a$ gives
\[
 I(a):=\int_0^a\frac{2x}{a^2}T(x)\,dx
 \le K'\sum_{j\ge1}j^2e^{-cj}
 \left(M^2/a^2+P(Y>M)e\right).
\]
For the inequality take $K\ge1$, split at $x=KjdM$, and above that point bound one tail by $P(Y>M)$ and integrate the other by changing variables to $x/(Kjd)$. The right side need not be $o(e)$ for a fixed $M$. Instead $\limsup_{a\to\infty}I(a)/e\le K''P(Y>M)$ since $a^2 e\to\infty$. Send $M\to\infty$ to get $I(a)=o(e)$. In particular $\delta^2=o(e)$ without any tail regularity. Corollary~\ref{c:partial} proves the norm equivalence and forces $ne=O(1)$ under convergence.

Even before this activity bound, the spectral and vector endpoint differences divided by $a$ vanish in probability by Lemma~\ref{l:geometry}. Thus endpoint convergence of either also forces the bound. For the spectral path, above a fixed length $m_0$ the exceptional probabilities sum to $O(e^{-cm_0})$. Outside those events a union bound at any scaled threshold $\epsilon a$ costs at most
\[
 \frac{n}{1\wedge\epsilon^2}\int_0^a (2x/a^2)T(x)\,dx=o(1)
\]
by monotonicity. The finite initial part is negligible as $a\to\infty$, then let $m_0\to\infty$. For each fixed vector the losses are bounded along the whole path almost surely by the same lemma. The resulting uniform errors give the stated joint convergence.
\end{proof}

\begin{corollary}[A sufficient condition outside the special linear group]\label{c:gl}
Keep the assumptions at the start of this section on the real invertible process, with $\E Y^2=\infty$, $Y=\log\|A_1\|$ possibly signed. The conclusions of Theorem~\ref{t:matrix} still hold along any indicated sequence for which
\[
 e_N(a):=\E[1\wedge (N(A_1)/a)^2]=O(e(a)).
\]
\end{corollary}
\begin{proof}
Split the integral instead at $x=KjM$. The same change of variable bounds it by a constant times $M^2/a^2+p(M)e_N(a)$. Division by $e(a)$ and the successive limits again give $o(1)$. The other steps use only the signed score comparison and Lemma~\ref{l:geometry}.
\end{proof}

\begin{example}[A mixed limit with no positive log moment]
Set $n_1=16$, $n_{j+1}=n_j^{4j+8}$. Start a law for $Y$ with mass $1/4$ at one. If $H_j$ is the second moment already placed before stage $j$, add mass $1/n_j$ at $a_j=\sqrt{n_jH_j}$ and $1/n_j^2$ at $T_j=n_j^{j+1}$. Place the remaining mass at zero. The total prescribed mass is less than one by geometric comparison. Then $H_{j+1}=2H_j+n_j^{2j}$, so $H_j\le n_j$ by induction, $T_{j-1}/a_j\to0$, $a_j/T_j\to0$. For each $\epsilon>0$ the terms $T_j^\epsilon/n_j^2$ diverge. For positive $Y$ use $\operatorname{diag}(e^Y,e^{-Y})$, and at zero use a rotation through an irrational multiple of $\pi$. The rotation excludes finite invariant line families. One may use iid letters, or a positive stationary two-state Markov chain choosing zero versus positive with these probabilities and drawing positive atoms independently given the states. For example mix the identity transition and independent resampling equally. The adjacent ratio is bounded above and below by the extreme transition-to-stationary ratios, also after projection.

At length $n_j$ and scale $a_j$ center the independent side by $b_{n_j}=n_j\E[Y\ind_{\{Y<a_j\}}]/a_j$. The smaller atoms have maximal scaled size tending to zero and total normalized second moment one. Their squared mean divided by $H_j$ tends to zero by splitting at a fixed cutoff and using Cauchy--Schwarz on the upper part. The atom at scaled size one has intensity one and the remaining larger atoms have combined intensity at most $1/n_j+O(n_j/n_{j+1})$. Thus the independent tests give drift one with compensation $\chi(1)=1$, truncated variance limit two and L\'evy measure $\delta_1$. The limit is standard Brownian motion plus an independent rate-one Poisson process. Theorem~\ref{t:matrix} gives the same conclusion for all corrected products.

The same law illustrates why bounded activity alone is insufficient. At lengths $n_j^2$ and scales $n_j\sqrt{2H_j}$ the atoms through $a_j$ contribute one to the capped activity after multiplication by the length. The atom $T_j$ contributes one more and later atoms contribute $O(n_j^2/n_{j+1})$. Yet $T_j/(n_j\sqrt{2H_j})\to\infty$, so the first tail condition in \eqref{e:act} fails. No centers can give endpoint tightness for the independent sums at these scales. In fact tight corrected norm endpoints would imply tight actual letter sums by Theorem~\ref{t:join}, also contradicting Lemma~\ref{l:activity}.
\end{example}

\subsection{A separate support criterion with growing losses}
The next consequence concerns finite variances of \emph{corrected} scores. It uses the directional conclusion of Lemma~\ref{l:geometry}, independently of partial attraction. Let a fixed stationary source on a Polish alphabet have support $\mathcal S$ at one site and both adjacent bounds. Take finitely many continuous maps $A_i$ to real invertible matrices with strongly irreducible projected supports, and a continuous real correction $h_0$ on $\mathcal S$. Write $B_i(w)$ for the product on a word $w$, and fix real $\theta_i$. Define
\[
 F(w)=\sum_i\theta_i\log\|B_i(w)\|-\sum_{x\ {\rm in}\ w} h_0(x),\qquad
 L(w)=\sum_i\theta_i\log\rho(B_i(w))-\sum_{x\ {\rm in}\ w} h_0(x)
\]
with letters counted with multiplicity.

\begin{corollary}\label{c:rigid}
Suppose $F_1\in L^2$, the individual log norm losses have uniformly bounded mean, and the signed joins of $F$ have second norm at most $K(1+j+k)^\gamma$ with $0\le\gamma<1/2$. Then $\lambda=\lim_m \E F_m/m$ exists. The following criteria for zero variance rate are equivalent.
\begin{align*}
 &\lim_m\Var F_m/m=0,\\
 &\sup_{w\in\mathcal S^*}|F(w)-|w|\lambda|<\infty,\\
 &L(w)=a|w|\ \text{for all }w\in\mathcal S^*\text{ and some common }a .
\end{align*}
In the last case $a=\lambda$. For a single log norm with coefficient one, zero rate is equivalent to simultaneous orthogonality of the matrices $e^{-h_0(x)-\lambda}A_1(x)$ in one choice of basis. In particular in dimension at least two a proximal support semigroup gives positive variance rate.
\end{corollary}
\begin{proof}
Write $B$ for the sum of the mean loss bounds weighted by $|\theta_i|$. Near-additivity with error $B$ gives existence of the drift and $|\E F_m-m\lambda|\le B$ by the same subadditive argument as for pressure. At zero variance rate Proposition~\ref{p:rigid} makes $X(w)=F(w)-|w|\lambda$ uniformly tight on random words.

Fix a middle word $w$ and take independent ordinary exterior words $u,z$ of arbitrary lengths. Then $X(uwz)-X(w)$ is tight uniformly, including in $w$. Indeed the exterior scores are tight. For each component the first loss is bounded by $\log(\|B_i(u)^*\|/\|B_i(u)^*v\|)$ on a top right direction $v$ of $B_i(w)$, by testing the transpose on a maximizing input of $B_i(w)^*$. The second is bounded by the forward directional loss for $B_i(z)$ on a top output of $B_i(w)B_i(u)$ after fixing $u$. Lemma~\ref{l:geometry} applies in the two orientations and a finite union bound suffices.

Given a positive-probability middle event $A$ of length $m$, two upper cuts dominate its conditional experiment by $C^2$ times independent exteriors with the middle drawn conditionally on $A$. Choose $K_0$ so the conditional difference just considered exceeds $K_0$ in magnitude with probability at most $1/4$, uniformly. Fix $J$ with $P(|X_n|>J)<1/4$ for all $n$. If $A=\{|X_m|>J+K_0\}$ has positive probability, then at each placement $A_j$ in a word of length $n\ge m$ the conditional probability of $|X_n|>J$ is at least $3/4$. Its average over placements differs from the unconditional probability by at most
\[
 \E\left|\frac{\sum_{j=0}^{n-m}\ind_{A_j}}{(n-m+1)P(A)}-1\right|\to0
\]
by ergodicity, which follows from fixed-source mixing. This is impossible. Continuity and the lower cuts giving full product support extend the bound to all words. Conversely a uniform bound gives zero rate. Applying the bound to powers and using the spectral radius formula gives the last condition with $a=\lambda$.

We prove the simultaneous closing needed for the reverse implication. In the direct sum of matrix spaces let $\Gamma$ consist of all tuples of products including the identity. Take the least finite union of linear subspaces containing $\Gamma$. It exists because such unions are closed under intersection of two and descending chains stabilize. Indeed a subspace in a finite union over $\R$ lies in one member, and in a strict descent of irredundant unions the counts of components in decreasing dimensions decrease lexicographically. The word points in any component escape every finite union of proper subspaces of it by minimality. Left multiplication by a tuple word maps the union into itself by taking its inverse image. Invertibility permutes the largest components. Their union is then also invariant under inverse images, so smaller components cannot map into one of the largest. Descending through dimensions gives a permutation of all components.

The kernel $\Gamma_0$ of this permutation action acts irreducibly in every projection. If it preserved a nonzero proper subspace, words with any fixed permutation $\pi$ would send it to the same subspace, by multiplying on the left by a fixed word $H_\pi$ of inverse permutation, available by taking powers. This would give a finite invariant union. Now take any limit tuple $(D_i)$ of separately norm-normalized words along a common permutation $\pi$. Each $T_i=H_{\pi,i}D_i$ is nonzero and belongs to the unital irreducible algebra spanned by the $i$th projection of $\Gamma_0$. The linear functional $Y\mapsto\tr(YT_i)$ cannot vanish on this algebra. Choose $v$ with $T_iv\ne0$. By irreducibility the algebra maps $T_iv$ onto the whole space, so some $Y$ sends it to $v$. Vanishing would give zero trace of every positive power of $YT_i$, contradicting its eigenvalue one by Newton's identities.

A component containing the identity contains all of $\Gamma_0$ because those elements preserve it by left multiplication. On this component every indicated trace functional on tuples is nonzero. Escape their finitely many kernels simultaneously with a word $G$. Then $G H_\pi$ has nonzero traces against all $D_i$. Compactness of the closure of normalized tuples and $\rho(M)\ge|\tr M|/d_M$ for a matrix of size $d_M$ give a finite menu of appended words $u$ such that for every $w$ some common $u$ satisfies
$|\log\rho(B_i(wu))-\log\|B_i(w)\||\le K_1$ for all $i$, using submultiplicativity for the upper side. Corrections and lengths on this menu are bounded. Apply the spectral condition to $wu$ to obtain $F(w)=a|w|+O(1)$ uniformly, and take expectations to identify $a$.

In the single case rescale each generator by $e^{-h_0(x)-\lambda}$. At zero rate the resulting irreducible semigroup of invertible matrices has constant spectral radius one. Protasov and Voynov \cite[Theorem 2]{PV} give a common basis in which all these matrices are orthogonal. The converse follows immediately from the spectral condition. In dimension at least two no product then has a simple eigenvalue strictly dominant in modulus, excluding proximality.
\end{proof}

\appendix
\section{Geometric estimates for the product comparison}\label{a:matrix}
We prove Lemma~\ref{l:geometry} under the hypotheses at the start of Section~\ref{s:matrix}. All constants in this appendix can depend on the fixed process. Write $s_1(G)\ge\cdots\ge s_d(G)$ for singular values and $G^*$ for transpose. The group $GL(d,\R)$ carries its usual topology. Every product of support letters is in the corresponding word support by repeated lower cuts.
\subsection{Qualitative transversality}

Let $\cK$ be the closure of all support products divided by their norms, including the identity. It is compact. Put $r=\min_{G\in\cK}\rank G$. Then for some $a\in(0,1]$,
\begin{equation}\label{eq:rank}
                     s_r(G)\ge a\norm G
\end{equation}
for all products and their normalized limits. Any nonzero product of such limits, renormalized, belongs to $\cK$ by approximation. When $r=d$ all directional, cut and log norm versus log spectral radius losses are at most $\log(1/a)$ by least stretch. For the remaining case the next lemma identifies the relevant planes.

\begin{lemma}\label{lem:plane}
On a two-sided stationary realization, almost surely all limits of normalized past products $A_0\cdots A_{1-n}$ have the same image $E$ of dimension $r$. All limits of normalized forward products $B_n=A_n\cdots A_1$ have the same row space $H$ of dimension $r$. Neither random plane is contained in a given proper hyperplane with positive probability. For $r<d$ one has $s_{r+1}(B_n)/\norm{B_n}\to0$ almost surely. Moreover
\begin{equation}\label{eq:inputs}
 \lim_{\delta\downarrow0}\sup_{\norm v=1}
 \Prob\left\{\inf_{n\ge1}\frac{\norm{B_nv}}{\norm{B_n}}\le\delta\right\}=0 .
\end{equation}
The statements apply also to the reversed transposed process.
\end{lemma}

\begin{proof}
Take the natural extension if necessary and work on the matrix sequence space. Transposition preserves strong irreducibility. Indeed if a finite union is invariant under the transposes, its largest-dimensional distinct members are permuted, since a real vector space cannot be a finite union of proper subspaces. Taking their annihilators gives a permuted family for the original generators.

On the product of the two-sided sequence space and projective space use the transformation $(x,[v])\mapsto(\shift x,[A_1v])$. Start from a fixed line over the stationary base and take Ces\`aro averages of forward images. The base marginal is fixed and the fiber compact, so tightness gives a weak subsequential limit. Continuity gives an invariant probability. At each iterate the present line is a function of the past, so the joint law of (past, line) and future is between $C^{\pm1}$ times the product of these marginals. Averaging preserves the bounds because the future marginal is fixed. Weak passage preserves them by testing nonnegative continuous functions.

Let $\zeta$ be the line marginal. With $P^{(n)}=A_0\cdots A_{1-n}$, the conditional law of the present line given the last $n$ past matrices lies between $C^{\pm1}$ times $P^{(n)}_*\zeta$. Indeed apply the lift comparison at time $-n$ and push the earlier line forward. Suppose some proper subspace $J$ has positive $\zeta$-mass and choose one of least dimension. Distinct subspaces of that dimension intersect in null sets, hence at each positive mass threshold there are only finitely many. Conditional probabilities of $J$ converge by the martingale convergence theorem to a variable of positive expectation. By taking a countable choice of threshold, on a set of positive probability the spaces $(P^{(n)})^{-1}J$ must eventually lie in a single finite family. From each member there is an inverse word that leaves the family. Otherwise the finite inverse orbit would be permuted by every inverse generator and thus by every generator. Exiting is open, so by full support and the reversed lower comparison there is a fixed positive conditional probability of exiting within a fixed bounded number of further letters from any member. Iterating rules out eventual confinement. Thus $\zeta$ gives zero mass to every proper subspace.

By martingale convergence on a countable determining family, the conditional line laws have an almost sure weak limit. Along any subsequence $P^{(n)}/\norm{P^{(n)}}\to D$, the pushforwards converge to $D_*\zeta$ by nullity of $\ker D$. The limiting conditional law is comparable to this pushforward and spans exactly $\im D$, since the inverse image of a proper subspace of $\im D$ is proper. This identifies a common measurable image plane for all such limits. Its containment in any fixed hyperplane has probability zero, by averaging the conditional measure.

To see that rank $r$ is attained on almost every path, fix $D_0\in\cK$ of rank $r<d$. For each $G\in\cK$, irreducibility supplies a support word with product $B$ such that $GBD_0\ne0$. Indeed the orbit of any nonzero vector in $\im D_0$ spans the space. The product has rank $r$ by minimality. Approximate $D_0$ by a normalized word. At any fixed tolerance this gives a right extension making $s_{r+1}/s_1$ smaller than the tolerance, robustly in $G$ and the extending letters. Compactness supplies a finite menu of such extensions. The reversed lower comparison gives a common positive success probability within a bounded length, after any exposed past. Repeated trials from arbitrary depths, for a countable sequence of tolerances tending to zero, give a rank-$r$ accumulation point. All other limits have the same image. For $r=d$ the assertion is automatic.

Apply this argument to reversed transposes for the forward row space. Compactness now gives the singular ratio assertion. For each fixed $v$ the infimum in \eqref{eq:inputs} is positive almost surely, since otherwise some limit would kill $v$. This infimum is a 1-Lipschitz function of $v$ on every path. Taking a convergent subsequence of any proposed exceptional sequence of unit vectors proves uniformity in \eqref{eq:inputs}.
\end{proof}

\subsection{Tests with two prescribed letters}\label{sec:tails}
Call a single-site event at a prescribed position a mark. For the intersection $M$ of at most two marks at different positions write $p_M$ for the product of their marginal probabilities, using $p_M=1$ in the absence of marks. We need the following estimate for $r<d$ in addition to the cut bound.
\begin{equation}\label{eq:singgap}
 \Prob\{s_{r+1}(B_n)>K e^{-cn}\norm{B_n},\ M\}\le K e^{-cn}p_M.
\end{equation}
Put $D_G(v)=\log(\norm G/\norm{Gv})$ for unit $v$ and write $\Delta_{k,m}$ for the loss on consecutive words of lengths $k,m$. We will prove, uniformly for deterministic lengths and inputs,
\begin{equation}\label{eq:tails}
 \Prob\{D_{B_n}(v)>x\}\le K\sum_{j\ge1}e^{-cj}p(x/(Kj)),\qquad
 \Prob\{\Delta_{k,m}>x\}\le T(x).
\end{equation}
The mark factors must remain present in exponentially small probabilities. This is why we keep forward and backward conditioning separate.

\subsection{A good block}
Suppose $r<d$. Fix $\epsilon=2^{-40}$. By Lemma~\ref{lem:plane} choose $0<b<1$ such that for a product $H$ of any length each of the failures
\[
                 \norm{Hv}<b\norm H,\qquad \norm{H^*u}<b\norm H
\]
has probability at most $\epsilon/(2C)$ for deterministic unit inputs. Choose $\eta>0$ sufficiently small as below, then a fixed length $l$ such that $s_{r+1}(H)>\eta\norm H$ has probability at most $\epsilon/(2C)$ for a block of that length. Include this last failure in each of the two tests. The forward input $v$ may depend on the preceding letters and the backward input $u$ on the following letters. The conditional probability of failure in the respective direction is at most $\epsilon$.

In a full product $SHP$ take $v$ a top output of $P$ and $u$ a top output of $S^*$. Singular inputs can be chosen measurably by projecting the first available basis vector on a top singular space and normalizing. With both tests passed,
\begin{equation}\label{eq:triple}
          \norm{SHP}\ge\kappa\norm S\norm H\norm P,
          \qquad \kappa=ab^2/2 .
\end{equation}
Indeed normalize $S,H$ separately. The backward test gives $\norm{SH}\ge b$, so $s_r(SH)\ge ab$ by \eqref{eq:rank}. Restricting $SH$ to the top $r$ right singular space of $H$ gives minimum stretch at least $ab-\eta$, by discarding an operator of norm at most $\eta$ and using the singular value perturbation bound. Any passing $v$ has projection of length at least $b-\eta$ there. The discarded part costs at most $\eta$. Choose $\eta$ with
$(ab-\eta)(b-\eta)-\eta\ge\kappa$. Thus $\norm{SHv}\ge\kappa$ for any passing forward input. Testing on a maximizing input of $P$ gives \eqref{eq:triple}.

\subsection{Counting in one filtration at a time}
For $s$ prescribed disjoint $l$-blocks with forward tests adapted from the left,
\begin{equation}\label{eq:marks}
 \Prob\{M,\ \text{all $s$ tests fail}\}
             \le C^2 p_M\,\epsilon^{\max(0,s-2)} .
\end{equation}
Drop the tests meeting either marked site. The remaining tested blocks and marked sites are disjoint. In chronological order each requirement has conditional probability at most $\epsilon$ for a test or $C$ times the marginal probability for a mark. Iterate conditional expectation starting at the last requirement. The same proof works in reverse for backward tests. It includes marks outside the tested interval. Thus among $k$ fixed blocks the probability of $M$ and at least $k/8$ failures of a given orientation is at most $K e^{-ck}p_M$, by summing over at most $2^k$ subsets. In particular if no block passes both tests, one orientation fails on at least half. This does not condition a test on both exteriors. A deterministic cyclic rotation of a finite sample changes its law by factors at most $C^2$, by comparing the two orders with independent pieces. The estimates apply to each such rotation.

\subsection{Separation with marks}
Define $g(G)=\norm{\bigwedge^{r+1}G}/\norm G^{r+1}$. By the singular value formula and \eqref{eq:rank} it lies between $a^r s_{r+1}(G)/\norm G$ and $s_{r+1}(G)/\norm G\le1$. Require also $\eta\kappa^{-(r+1)}\le1/2$. By exterior submultiplicativity and \eqref{eq:triple}, $g(SHP)\le g(P)/2$ at a double success.

Lay out $k=\lfloor n/l\rfloor$ blocks and a final remainder. In the current prefix take the rightmost double success and remove it and all following letters. Recompute backward tests at the new endpoint and repeat until no success remains. If at least $k/4$ blocks are selected, $g(B_n)\le2^{-k/4}$. Otherwise prescribe the entire set of selected indices. An unselected block failed a test when inspected in the prefix ending just before the next selected block to its right, or at the original endpoint when there is none. These prescribed endpoints are deterministic. Forward inputs use the actual prefix and each backward input uses only letters to its right up to the prescribed endpoint. More than $3k/4$ blocks were skipped, hence at least $3k/8$ failures occurred in one direction. Dropping the other constraints and summing \eqref{eq:marks} over selected sets, orientations and failure subsets gives the bound
\[
       2\cdot4^k C^2 p_M\,\epsilon^{\max(0,\lceil3k/8\rceil-2)}.
\]
This is exponentially small in $k$ times $p_M$, proving \eqref{eq:singgap} with a change of constants for short words.

\subsection{Searching from a cut}
For a vector start at the beginning of the sample and test successive complete $l$-blocks. Use the normalized image of the given vector under the preceding product as forward input. At a double success the vector version of \eqref{eq:triple} bounds the total loss by $\log(1/\kappa)$ plus the sum of $N(A_i)$ preceding that block. With no success the sum over the whole word suffices.

For a matrix cut use the top output tests in \eqref{eq:triple} relative to the full word. The loss at either boundary of a double success is at most $\log(1/\kappa)$. Moving a cut past a letter $A$ changes the loss by at most $N(A)$, since both changes of log norm in the direction of adding $A$ lie in $[-\log\norm{A^{-1}},\log\norm A]$. At an endpoint the loss is zero.

Search in complete $l$-blocks outward on each side of the cut. On each side use the index of the first double success or one plus the number of complete blocks if none passes, using the endpoint then. Let $J_0$ be the larger index, or the sole index for a vector. For every $j\ge1$,
\begin{equation}\label{eq:search}
                 \Prob(M,\ J_0\ge j)\le K e^{-cj}p_M .
\end{equation}
Indeed at least one search had $j-1$ unsuccessful blocks, so the preceding one-direction count applies. On $\{J_0=j\}$ the loss is bounded by a constant plus the sum of condition logs over the nearest at most $jl$ letters on each side \emph{separately}. Thus for $t>2\log(1/\kappa)$ a cut loss greater than $t$ needs a letter with $N>t/(2jl)$ in each window. For a vector one letter is needed. Sum \eqref{eq:search} with these marks over at most $(1+jl)^2$ choices of positions, then over $j$, absorbing the polynomial into the exponential. This proves \eqref{eq:tails} at large $t$. For bounded $t$ enlarge $K$ using $p(t_0)>0$ at some $t_0>0$, unless the matrices are conformal almost surely, when the losses vanish. This also covers the bounded losses at $r=d$.

\subsection{Spectral radii on the same paths}\label{app:spectral}
Put $H_n=\log\norm{B_n}-\log\rho(B_n)$. For $r=d$ the least stretch bound suffices, with the same bounded-threshold convention as above. Assume $r<d$.

\smallskip\noindent\emph{Four factors.}
Use the constants of the good block tests, with $\eta$ decreased before choosing $l$ if needed. Suppose four factors $G_1,\ldots,G_4$ in cyclic order have $s_{r+1}(G_i)\le\eta\norm{G_i}$ and each cyclic neighbor product has norm at least $b$ times the product of the norms. Then
\begin{equation}\label{eq:circle}
            \rho(G_4G_3G_2G_1)\ge c_0\prod_{i=1}^4\norm{G_i}
\end{equation}
for a fixed $c_0>0$. To prove this, normalize each $\bigwedge^r G_i$ by its norm. Its second singular value is at most $\eta/a$, so it differs from some unit rank-one $x_i y_i^*$ by at most $\eta/a$. By \eqref{eq:rank} the product of two adjacent normalized exterior factors has norm at least $(ab)^r$. Each $|y_{i+1}^*x_i|$ is at least $(ab)^r-2\eta/a$ with cyclic indexing. The trace of the product of the four rank-one matrices is the product of the four pairings. Its difference from the normalized exterior trace is at most $4\binom dr\eta/a$ by telescoping. Choose $\eta$ small enough that the latter trace stays bounded away from zero in absolute value. Use $\rho(\bigwedge^r G)\le\rho(G)^r$, the trace bound on the spectral radius and $\norm{\bigwedge^rG_i}\ge a^r\norm{G_i}^r$ to get \eqref{eq:circle}.

\smallskip\noindent\emph{A positive proportion of rotations.}
For large $n$ take $j=\lfloor n/(8l)\rfloor$ consecutive candidate $l$-blocks at the beginning and $j$ just after $\lfloor n/2\rfloor$. Choose $A$ from the first list and $B$ from the second. In cyclic order write $A,X,B,Y$ for the blocks and intervening arcs. Both arcs have length at least $n/4$. Except on an event $E_n$ with
\[
                  \Prob(E_n\cap M)\le K e^{-cn}p_M
\]
for every choice of marks as in \eqref{eq:marks}, at least $j^2/2$ pairs satisfy the hypotheses of \eqref{eq:circle}. Here are the details.

All intervening arcs have the required singular ratio except with marked probability $Kj^2e^{-cn}p_M$ by \eqref{eq:singgap}, using deterministic rotations for wrapped arcs. Fix $B$. Read from just after $B$ up to just before it, leaving $B$ at the end of the rotated sample for any marks there. Test each $A$ against its prefix $Y$ and suffix $X$ as in \eqref{eq:triple}. Forward success gives $\norm{AY}\ge b\norm A\norm Y$ and backward success gives $\norm{XA}\ge b\norm X\norm A$. Include the ratio test on $A$. By \eqref{eq:marks} in the two orientations at threshold $j/8$, at most $j/4$ choices fail except with marked probability $K e^{-cj}p_M$. Fixing $A$ instead and reading from just after it gives the same count for $B$ and the other two neighbors. The union over the $2j$ fixed choices costs only a polynomial. Each list of requirements loses at most $j^2/4$ pairs, proving the assertion. Short lengths can all be placed in $E_n$.

On $E_n^c$ at least $j/2$ distinct beginning blocks occur in successful pairs. For any such block let $P,S$ be the original prefix and suffix products at the cut just before it. The rotated norm $\norm{PS}$ is at most the product of the four norms, while the spectral radius is unchanged by rotation. Hence \eqref{eq:circle} implies
\[
 H_n\le\log(1/c_0)+\Delta(S,P).
\]
Indeed $\rho(SP)=\rho(PS)\ge c_0\norm{PS}$ and $\norm{SP}\le\norm S\norm P$. The empty prefix has zero cut loss. Write $P_i,S_i$ for the pieces at the $j$ deterministic candidate cuts and let $T$ be the cut bound from \eqref{eq:tails}. For $t>0$,
\[
 \Prob\{H_n>t+\log(1/c_0),\,E_n^c\}
 \le\frac2j\sum_{i=1}^j\Prob\{\Delta(S_i,P_i)>t\}\le 2C^2 T(t).
\]
The first inequality counts all successful beginning blocks. The second compares each deterministic rotation with the ordinary law. This avoids a length factor on the common tail. For $x>2\log(1/c_0)$ use $t=x/2$ and enlarge $K$. For bounded $x$ argue as in \eqref{eq:tails}.\hfill$\square$

\begin{samepage}
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra 6.3 and generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{samepage}

\end{document}